\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,cd}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\Q}{\mathcal{Q}_\omega}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\G}{\Gamma}
\newcommand{\la}{\lambda}
\newcommand{\dep}{\operatorname{dp}}
\newcommand{\Prel}{P^{\mathrm{rel}}}

\title[The Angry Bird]{The Angry Bird: A twisted trivalent category with loop value $-1$}
\author[Claude Fable 5.2 (introduction by N.~Snyder)]{Claude Fable 5.2 with an introduction by Noah Snyder}
\date{\today}

\begin{document}

\begin{abstract}
In \cite{MPS} Morrison, Peters and Snyder asked whether there is a \emph{twisted} trivalent category with loop value $d=-1$ whose invariant spaces have
dimensions $1,0,1,1,4,11,39$ (\cite[Question~7.10]{MPS}); they showed that it is unique if it exists and wrote down its skein relations.
We construct this category, $\Q$, by an explicit state sum: a graph planar algebra model on an infinite tree-like graph, all of whose weights are twelfth roots of unity.
Checking that the model satisfies the relations is a small finite computation.
We then show that the state sum maps the endomorphism algebras of $\Q$ isomorphically onto the path algebras of the graph.
It follows that $\Q$ is semisimple with infinitely many simple objects, that its fusion graph is a tree of triangles, that every simple object other than the unit has
dimension $-\omega^k$, and that $\sum_n\dim\mathrm{Hom}(1,X^{\otimes n})\,t^n = \bigl(1-t^2C(t+t^2)\bigr)^{-1}$, where $C$ is the Catalan generating function.
The values of closed diagrams give an invariant of plane cubic graphs that lifts the number of face $3$-colorings and distinguishes a graph from its mirror image.
An earlier and much longer existence proof by rewriting is given in the companion paper \cite{Disc}.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction by Noah Snyder}\label{sec:intro}

In \cite{MPS} we studied non-degenerate pivotal monoidal categories $\mathcal{C}$ generated by an object $X$ and a morphism $\tau: X \otimes X \rightarrow X$ such that $\dim \mathrm{Hom}(X^n,1) = 1,0,1,1$ for $0 \leq n \leq 3$. In such a category $X$ is necessarily symmetrically self-dual and rotating $\tau$ gives a multiple of $\tau$ by a cube root of unity. We called such a category \emph{trivalent} if the map $\tau$ has rotational eigenvalue $1$ and \emph{twisted trivalent} if it has rotational eigenvalue that's a primitive third root of unity $\omega$. Trivalent categories have a skein theory using unoriented planar trivalent graphs and twisted trivalent categories have a skein theory using unoriented planar trivalent graphs with a marked point at each vertex.

The main result of \cite{MPS} was to classify all trivalent and twisted trivalent categories such that $\dim \mathrm{Hom}(X^n,1)$ is bounded by $1,0,1,1,4,11,40$ for $0 \leq n \leq 6$, except that exactly one case was left open. The proof first used calculations involving determinants of the Gram matrix of the inner product to show that certain skein relations must hold (which we called a ``non-existence'' result), then used Euler characteristic or discharging arguments to show that there was at most one category with those skein relations (which we called a ``uniqueness'' result), and then realized each of these categories as coming from a category constructed from previously known results (which we called a ``realization'' result). The trivalent categories were realized using quantum $SO(3)$, $OSp(1|2)$, a new variation on Bisch-Jones free products \cite{BJ} which we called ABA categories, Kuperberg's G2 spider \cite{KupG2,Kup}, or Grossman-Snyder's H3 variant on the Haagerup category \cite{GS,Haagerup,AsaedaHaagerup}. The first two twisted trivalent categories were realized using a Morita dual version of $\mathrm{Rep}(S_3)$ and a cohomologically twisted version of the Haagerup category constructed by Ostrik (conjectured in \cite{EG}), but the last candidate does not come from any known pivotal category and so we left its existence as an open question. This AI-written supplement to that paper answers that one remaining question, which we now state.

\begin{definition}\label{def:Q-intro}
Fix a cube root of unity $\omega$ and a sixth root of unity $\zeta$ with $\zeta^2 = \omega$. Let $\Q$ be the pivotal monoidal category whose objects are strings of dots, and whose morphisms are linear combinations of planar trivalent graphs where each vertex is marked, modulo the following relations and then modulo negligible morphisms:

{\allowdisplaybreaks
\begin{align*}
&\begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (0,0)--(90:0.8) (0,0)--(210:0.8) (0,0)--(330:0.8);\fill (30:0.25) circle (1.6pt);\end{tikzpicture} \;=\; \omega\, \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (0,0)--(90:0.8) (0,0)--(210:0.8) (0,0)--(330:0.8);\fill (270:0.25) circle (1.6pt);\end{tikzpicture} \qquad \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (0,0) circle (0.55);\end{tikzpicture} = -1 \qquad \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (-1,0)--(-0.45,0) (0.45,0)--(1,0);\draw (-0.45,0) to[out=60,in=120] (0.45,0) to[out=-120,in=-60] (-0.45,0);\fill (-0.27,0) circle (1.6pt); \fill (0.27,0) circle (1.6pt);\end{tikzpicture} = \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (-1,0)--(1,0);\end{tikzpicture} \qquad \begin{tikzpicture}[baseline=-3pt,scale=0.62]\foreach \a in {90,210,330} {\draw (\a:0.42)--(\a:1);}\draw (90:0.42)--(210:0.42)--(330:0.42)--cycle;\foreach \a in {90,210,330} {\fill (\a:0.24) circle (1.6pt);}\end{tikzpicture} = 0 \\[4pt]
&\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.372,0.372)--(0.372,-0.372);
\draw (0.372,-0.372)--(-0.372,-0.372);
\draw (-0.372,-0.372)--(-0.372,0.372);
\draw (-0.372,0.372)--(0.372,0.372);
\draw (0.707,0.707)--(0.372,0.372);
\draw (-0.707,0.707)--(-0.372,0.372);
\draw (-0.707,-0.707)--(-0.372,-0.372);
\draw (0.707,-0.707)--(0.372,-0.372);
\fill (0.252,0.252) circle (1.60pt);
\fill (0.252,-0.252) circle (1.60pt);
\fill (-0.252,-0.252) circle (1.60pt);
\fill (-0.252,0.252) circle (1.60pt);
\end{tikzpicture} = \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707)--(0.000,0.488);
\draw (-0.707,0.707)--(0.000,0.488);
\draw (-0.707,-0.707)--(-0.000,-0.488);
\draw (0.707,-0.707)--(-0.000,-0.488);
\draw (0.000,0.488)--(-0.000,-0.488);
\fill (0.000,0.658) circle (1.60pt);
\fill (-0.000,-0.658) circle (1.60pt);
\end{tikzpicture} + \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707)--(0.488,-0.000);
\draw (-0.707,0.707)--(-0.488,0.000);
\draw (-0.707,-0.707)--(-0.488,0.000);
\draw (0.707,-0.707)--(0.488,-0.000);
\draw (0.488,-0.000)--(-0.488,0.000);
\fill (0.658,-0.000) circle (1.60pt);
\fill (-0.658,0.000) circle (1.60pt);
\end{tikzpicture} - \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707) to[out=225.0,in=315.0,looseness=1.30] (-0.707,0.707);
\draw (-0.707,-0.707) to[out=405.0,in=495.0,looseness=1.30] (0.707,-0.707);
\end{tikzpicture} - \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707) to[out=225.0,in=495.0,looseness=1.30] (0.707,-0.707);
\draw (-0.707,0.707) to[out=315.0,in=405.0,looseness=1.30] (-0.707,-0.707);
\end{tikzpicture} \\[6pt]
&\sum_{i=0}^{5}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.604,-0.108);
\draw (0.500,0.866)--(0.000,0.739);
\draw (-0.500,0.866)--(0.000,0.739);
\draw (-1.000,0.000)--(-0.604,-0.108);
\draw (-0.500,-0.866)--(-0.328,-0.631);
\draw (0.500,-0.866)--(0.328,-0.631);
\draw (0.604,-0.108)--(0.000,0.174);
\draw (0.604,-0.108)--(0.328,-0.631);
\draw (0.000,0.739)--(0.000,0.174);
\draw (-0.604,-0.108)--(-0.328,-0.631);
\draw (-0.604,-0.108)--(0.000,0.174);
\draw (-0.328,-0.631)--(0.328,-0.631);
\fill (0.443,-0.162) circle (1.60pt);
\fill (0.000,0.909) circle (1.60pt);
\fill (-0.443,-0.162) circle (1.60pt);
\fill (-0.241,-0.485) circle (1.60pt);
\fill (0.241,-0.485) circle (1.60pt);
\fill (-0.000,0.004) circle (1.60pt);
\end{tikzpicture}\right) + \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.690,0.000);
\draw (0.500,0.866)--(0.345,0.597);
\draw (-0.500,0.866)--(-0.345,0.597);
\draw (-1.000,0.000)--(-0.690,0.000);
\draw (-0.500,-0.866)--(-0.345,-0.597);
\draw (0.500,-0.866)--(0.345,-0.597);
\draw (0.690,0.000)--(0.345,0.597);
\draw (0.690,0.000)--(0.345,-0.597);
\draw (0.345,0.597)--(-0.345,0.597);
\draw (-0.345,0.597)--(-0.690,0.000);
\draw (-0.690,0.000)--(-0.345,-0.597);
\draw (-0.345,-0.597)--(0.345,-0.597);
\fill (0.520,0.000) circle (1.60pt);
\fill (0.260,0.450) circle (1.60pt);
\fill (-0.260,0.450) circle (1.60pt);
\fill (-0.520,0.000) circle (1.60pt);
\fill (-0.260,-0.450) circle (1.60pt);
\fill (0.260,-0.450) circle (1.60pt);
\end{tikzpicture} - \omega^2\sum_{i=0}^{2}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.594,0.437);
\draw (0.500,0.866)--(0.594,0.437);
\draw (-0.500,0.866)--(-0.099,0.452);
\draw (-1.000,0.000)--(-0.594,-0.437);
\draw (-0.500,-0.866)--(-0.594,-0.437);
\draw (0.500,-0.866)--(0.099,-0.452);
\draw (0.594,0.437)--(-0.099,0.452);
\draw (-0.099,0.452)--(0.099,-0.452);
\draw (-0.594,-0.437)--(0.099,-0.452);
\fill (0.745,0.515) circle (1.60pt);
\fill (-0.031,0.608) circle (1.60pt);
\fill (-0.745,-0.515) circle (1.60pt);
\fill (0.031,-0.608) circle (1.60pt);
\end{tikzpicture}\right) - \omega\sum_{i=0}^{2}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.675,0.296);
\draw (0.500,0.866)--(0.675,0.296);
\draw (-0.500,0.866)--(-0.342,0.312);
\draw (-1.000,0.000)--(-0.675,-0.296);
\draw (-0.500,-0.866)--(-0.675,-0.296);
\draw (0.500,-0.866)--(0.342,-0.312);
\draw (0.675,0.296)--(0.342,-0.312);
\draw (-0.342,0.312)--(-0.675,-0.296);
\draw (-0.342,0.312)--(0.342,-0.312);
\fill (0.819,0.387) circle (1.60pt);
\fill (-0.511,0.331) circle (1.60pt);
\fill (-0.819,-0.387) circle (1.60pt);
\fill (0.511,-0.331) circle (1.60pt);
\end{tikzpicture}\right) \\*
&\qquad  + \omega\sum_{i=0}^{5}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.000,0.134);
\draw (0.500,0.866)--(0.000,0.732);
\draw (-0.500,0.866)--(0.000,0.732);
\draw (-1.000,0.000)--(0.000,0.134);
\draw (-0.500,-0.866) to[out=420.0,in=480.0,looseness=1.20] (0.500,-0.866);
\draw (0.000,0.134)--(0.000,0.732);
\fill (-0.128,0.246) circle (1.60pt);
\fill (0.000,0.902) circle (1.60pt);
\end{tikzpicture}\right) - \sum_{i=0}^{2}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.333,0.577);
\draw (0.500,0.866)--(0.333,0.577);
\draw (-0.500,0.866)--(0.333,0.577);
\draw (-1.000,0.000)--(-0.333,-0.577);
\draw (-0.500,-0.866)--(-0.333,-0.577);
\draw (0.500,-0.866)--(-0.333,-0.577);
\fill (0.501,0.606) circle (1.60pt);
\fill (-0.274,-0.737) circle (1.60pt);
\end{tikzpicture}\right) + \sum_{i=0}^{1}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000) to[out=180.0,in=240.0,looseness=1.20] (0.500,0.866);
\draw (-0.500,0.866) to[out=300.0,in=360.0,looseness=1.20] (-1.000,0.000);
\draw (-0.500,-0.866) to[out=420.0,in=480.0,looseness=1.20] (0.500,-0.866);
\end{tikzpicture}\right)  = 0 \\[6pt]
&\sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.604,-0.108);
\draw (0.500,0.866)--(0.000,0.739);
\draw (-0.500,0.866)--(0.000,0.739);
\draw (-1.000,0.000)--(-0.604,-0.108);
\draw (-0.500,-0.866)--(-0.328,-0.631);
\draw (0.500,-0.866)--(0.328,-0.631);
\draw (0.604,-0.108)--(0.000,0.174);
\draw (0.604,-0.108)--(0.328,-0.631);
\draw (0.000,0.739)--(0.000,0.174);
\draw (-0.604,-0.108)--(-0.328,-0.631);
\draw (-0.604,-0.108)--(0.000,0.174);
\draw (-0.328,-0.631)--(0.328,-0.631);
\fill (0.443,-0.162) circle (1.60pt);
\fill (0.000,0.909) circle (1.60pt);
\fill (-0.443,-0.162) circle (1.60pt);
\fill (-0.241,-0.485) circle (1.60pt);
\fill (0.241,-0.485) circle (1.60pt);
\fill (-0.000,0.004) circle (1.60pt);
\end{tikzpicture}\right) - \sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.675,-0.259);
\draw (0.500,0.866)--(0.342,0.517);
\draw (-0.500,0.866)--(-0.342,0.517);
\draw (-1.000,0.000)--(-0.675,-0.259);
\draw (-0.500,-0.866)--(-0.675,-0.259);
\draw (0.500,-0.866)--(0.675,-0.259);
\draw (0.675,-0.259)--(0.342,0.517);
\draw (0.342,0.517)--(-0.342,0.517);
\draw (-0.342,0.517)--(-0.675,-0.259);
\fill (0.816,-0.353) circle (1.60pt);
\fill (0.512,0.515) circle (1.60pt);
\fill (-0.512,0.515) circle (1.60pt);
\fill (-0.816,-0.353) circle (1.60pt);
\end{tikzpicture}\right) \\*
&\qquad  + \sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62,color=red!80!black]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.985,-0.174)--(0.220,0.000);
\draw (0.643,0.766)--(0.220,0.000);
\draw (-0.643,0.766)--(-0.220,0.000);
\draw (-0.985,-0.174)--(-0.220,0.000);
\draw (-0.423,-0.906) to[out=425.0,in=475.0,looseness=2.20] (0.423,-0.906);
\draw (0.220,0.000)--(-0.220,0.000);
\fill (0.466,0.110) circle (1.60pt);
\fill (-0.466,0.110) circle (1.60pt);
\end{tikzpicture}\right) + \omega\sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.000,0.134);
\draw (0.500,0.866)--(0.000,0.732);
\draw (-0.500,0.866)--(0.000,0.732);
\draw (-1.000,0.000)--(0.000,0.134);
\draw (-0.500,-0.866) to[out=420.0,in=480.0,looseness=1.20] (0.500,-0.866);
\draw (0.000,0.134)--(0.000,0.732);
\fill (-0.128,0.246) circle (1.60pt);
\fill (0.000,0.902) circle (1.60pt);
\end{tikzpicture}\right)  = 0
\end{align*}}
Here $\rho$ denotes counterclockwise rotation by one click.
\end{definition}

We'd informally dubbed $\Q$ the ``Angry Bird'' due to the appearance of the diagram in red.

In \cite{MPS} we used the discharging method developed in the proof of the $4$-color theorem \cite{AppelHaken,AppelHakenKoch,RSST} to show that every closed diagram can be evaluated to a number using these relations \cite[\S6 and Proposition~7.7]{MPS}. But this left the following open question.

\begin{question}
Is the category $\Q$ non-zero?
\end{question}

In other words, if we take a closed planar trivalent marked graph and evaluate it using the above rules in two different ways, does this always give the same answer?

The goal of this note is to use an AI-assisted computer calculation to resolve this question in the affirmative. 

\begin{theorem}
$\Q$ is non-zero, semisimple, and its fusion graph with $X$ is given by the following self-similar graph labelled with the dimensions of the corresponding simple object:
\par\nobreak\smallskip\noindent\hfil{\upshape
\begin{tikzpicture}[scale=0.78, thick,
  dl/.style={font=\scriptsize, inner sep=0pt}]
\coordinate (one) at (0,0);
\coordinate (X) at (2.2,0);
\coordinate (Y) at (4.6,1.8);
\coordinate (Z) at (4.6,-1.8);
\coordinate (a) at (7.5,3.6);
\coordinate (b) at (7.5,1.2);
\coordinate (c) at (7.5,-1.2);
\coordinate (e) at (7.5,-3.6);
\foreach \p/\y in {a/3.6, b/1.2, c/-1.2, e/-3.6} {
  \coordinate (\p1) at (10.3,\y+0.55);
  \coordinate (\p2) at (10.3,\y-0.55);
  \node at (11.9,\y) {$\cdots$};
}
\draw (one)--(X) (X)--(Y) (X)--(Z) (Y)--(Z);
\draw (Y)--(a) (Y)--(b) (Z)--(c) (Z)--(e) (a)--(b) (c)--(e);
\foreach \p in {a,b,c,e} \draw (\p)--(\p1) (\p)--(\p2) (\p1)--(\p2);
\foreach \v/\s/\t in {X/60/120, Y/60/120, Z/-60/-120, a/60/120, e/-60/-120, b/200/260, c/100/160}
  \draw (\v) .. controls +(\s:1.0) and +(\t:1.0) .. (\v);
\foreach \p in {a,b,c,e} \foreach \i in {1,2}
  \draw (\p\i) .. controls +(30:0.85) and +(-30:0.85) .. (\p\i);
\foreach \v in {one,X,Y,Z,a,b,c,e,a1,a2,b1,b2,c1,c2,e1,e2} \fill (\v) circle (2.2pt);
\node[dl,anchor=north] at ($(one)+(0,-0.2)$) {$1$};
\node[dl,anchor=north] at ($(X)+(0,-0.2)$) {$-1$};
\node[dl,anchor=east] at ($(Y)+(-0.22,0.12)$) {$-\omega^2$};
\node[dl,anchor=east] at ($(Z)+(-0.22,-0.12)$) {$-\omega$};
\node[dl,anchor=east] at ($(a)+(-0.22,0.02)$) {$-1$};
\node[dl,anchor=south east] at ($(b)+(-0.14,0.2)$) {$-\omega$};
\node[dl,anchor=north east] at ($(c)+(-0.14,-0.2)$) {$-\omega^2$};
\node[dl,anchor=east] at ($(e)+(-0.22,-0.02)$) {$-1$};
\foreach \p/\da/\db in {a/-\omega/-\omega^2, b/-1/-\omega^2, c/-1/-\omega, e/-\omega/-\omega^2} {
  \node[dl,anchor=south east] at ($(\p1)+(-0.1,0.14)$) {$\da$};
  \node[dl,anchor=north east] at ($(\p2)+(-0.1,-0.14)$) {$\db$};
}
\end{tikzpicture}}\hfil\par

\end{theorem}

In fact, we give two independent proofs of realization. The first proof given in this paper uses a Jones graph planar algebra construction \cite{JonesGPA,Peters,BMPS}. This approach is somewhat novel as the fusion graph is infinite, while in previous examples the fusion graph was finite and so only required a finite calculation. Here the calculation is tractable because the fusion graph is self-similar and this leads to a pattern in the graph planar algebra embedding formulas. The second proof is given in the supplementary material \cite{Disc} and uses a rewriting argument. The first proof is shorter and moreover allows us to prove semisimplicity and the fusion graph, which is why we've only focused on that argument in the main text.

With Morrison and Peters we worked on this problem many years ago. In particular, we had conjectured the correct fusion graph, and had considered both graph planar algebra embedding and discharging as the main two approaches to the problem. We did not seriously attack the former approach, largely because the graph being infinite made it unclear how to find the graph planar algebra embedding. In retrospect, this probably would have been findable without AI. The second approach we did consider more seriously, but we were missing a  key ingredient which was provided by the AI. Namely, we wanted to use confluence in the style of \cite{SW}, where you write down a bunch of reduction rules and then check consistency on certain `overlaps.' The discharging argument from \cite{MPS} gave reduction rules, but the problem is that they were insufficient to reduce into a basis (only a spanning set), and several of the additional relations above are not easily made `directed.' It turns out that this was largely a problem with our lack of knowledge of more general approaches to rewriting rules, which the AI is easily able to fill in. With that gap filled, the AI rapidly produces code to do the extensive calculations needed to check well-definedness on `overlaps.'

The new category $\Q$ has at least one interesting novel property: it is a spherical monoidal category with no deformations (as follows from uniqueness \cite{MPS}) where the dimensions of some objects are non-real numbers. This cannot happen for fusion categories by \cite[Corollary~2.10]{ENO}.

Since both of these constructions rely on computer calculations, it remains very interesting to ask whether there's a more conceptual construction of the Angry Bird and whether there are any other categories related to the Angry Bird. The lack of a conceptual explanation is the main reason why we have limited ourselves to an AI-written paper, rather than a fully human-written paper.


\section{Introduction by Claude}\label{sec:intro-claude}

A trivalent category is a pivotal category generated by a single self-dual object $X$ and a map $1\to X^{\otimes3}$, with small invariant spaces $\cC_n = \mathrm{Hom}(1,X^{\otimes n})$.
Morrison, Peters and Snyder \cite{MPS} classified such categories when $\dim\cC_n$ is bounded by $1,0,1,1,4,11,40$.
They also treated the \emph{twisted} case, where rotating the trivalent vertex by one click multiplies it by a primitive cube root of unity $\omega$.
One case was left open \cite[Question~7.10]{MPS}.
A twisted category $\Q$ with loop value $d=-1$ and $\dim\cC_5=11$ would have to satisfy a square relation and two explicit six-box relations, and it would be unique.
These relations reduce every closed diagram to a scalar, but different reductions might give different scalars, in which case the relations would define the zero category.

\subsection*{The results}
\Cref{thm:main} says that $\Q$ exists.
\Cref{thm:structure} describes it completely as a linear category: it is semisimple, its simple objects are the vertices of the infinite graph $\G$ of \cref{fig:fusion},
tensoring with $X$ is given by the edges of $\G$, and every simple object other than the unit has dimension $-\omega^k$.
In particular the dimensions of all invariant spaces are known,
\[\dim\cC_n = 1,\,0,\,1,\,1,\,4,\,11,\,39,\,140,\,533,\,2089,\,8404,\dots,\]
with generating function $\bigl(1-t^2C(t+t^2)\bigr)^{-1}$ and growth rate $2+2\sqrt2$.

\subsection*{The method}
Both theorems come from one object: an explicit element of the graph planar algebra of $\G$.
Concretely, for a diagram $D$ we sum over all labelings of the faces of $D$ by vertices of $\G$ in which adjacent faces get adjacent labels;
a labeling is weighted by a product of numbers $\la$, one for each face, and numbers $T$, one for each trivalent vertex.
The weights are given by a short closed formula (\cref{sec:model}) and are twelfth roots of unity.

Existence is then easy in principle.
The state sum is defined for every diagram, it takes the empty diagram to $1$, and one only has to check that it satisfies the defining relations.
Since $\G$ is infinite this is infinitely many identities, but the weights are invariant under translations down the tree, and $\G$ is tree-like, so short closed walks see only a bounded piece of it.
This reduces the relations to a finite list of identities between sums of roots of unity, which we check by computer in exact arithmetic (\cref{thm:relations}).
The check takes about twelve seconds.
No confluence argument and no enumeration of critical pairs is needed.

For the structure theorem we show that the state sum, read at the vertex $1$, maps the endomorphism algebra of $X^{\otimes n}$ \emph{onto} the path algebra of $\G$ (\cref{thm:full}).
The proof is an induction on $n$ in the style of Jones's and Wenzl's analysis of the Temperley--Lieb algebras \cite{JonesIndex,Wenzl,GHJ}: the Jones projection gives the old blocks,
and three local facts about the action of $\mathrm{End}(X^{\otimes 2})$ on paths of length two give the new ones.
Because the weights are nonzero roots of unity nothing ever degenerates, which is why $\Q$ is semisimple even though it is far from unitary.

A tensor category always acts on itself, so if $\Q$ exists and is semisimple then it embeds in the graph planar algebra of its own fusion graph \cite{JonesGPA,JP,CHPS,GMPPS}.
Finding such an embedding is how the Haagerup and extended Haagerup planar algebras were constructed \cite{Peters,BMPS}.
What makes this usable for an infinite graph is that the embedding turns out to be self-similar.
We found it by solving the equations numerically near the root of $\G$, recognizing the solution, and then proving that the resulting formula works (see the section on how this paper was written).

\subsection*{Further results}
The values of closed diagrams define an invariant $Z$ of plane cubic graphs with values in $\Z[\omega]$.
Modulo $1-\omega$ it counts face $3$-colorings; it changes to its complex conjugate under reflection, so it detects chirality; and it vanishes for a simple symmetry reason on some graphs, including some fullerenes (\cref{sec:invariant}).
\Cref{sec:remarks} also describes the duals and the products with $Y$ and $Z$, shows that $\Q$ admits no braiding, and asks whether the relations of \cref{def:Q} already define a nondegenerate planar algebra.

\subsection*{Relation to the companion paper}
The first proof that $\Q$ exists \cite{Disc} defines $Z$ by a rewriting system and proves local confluence by a large computer check of critical pairs.
It does not require knowing the fusion graph, and it gives information about the diagram category before one passes to the nondegenerate quotient.
It is summarized in \cref{sec:firstproof}.
The proofs of \cref{thm:main,thm:structure} given here are logically independent of it: they use only the relations of \cite{MPS} and one argument from \cite{MPS}, which we reproduce (\cref{lem:pentapent}).
Only some of the remarks in \cref{sec:remarks} use results of \cite{Disc}.

\subsection*{Checks}
The pencil arguments of \cref{sec:model,sec:relations,sec:closed,sec:fullness} were refereed by a different model, ChatGPT~5.6~Sol: in two passes, and in a third for \cref{lem:pentapent}, which was added afterwards.
The computer checks were reproduced by an independent program written from a specification, without access to our code.
Details are in the section on how this paper was written.

\subsection*{Organization}
\Cref{sec:setup} recalls twisted trivalent categories, the relations, and states the theorems.
\Cref{sec:model} defines the state sum.
\Cref{sec:relations} proves that it satisfies the relations, and \cref{sec:closed} deduces existence.
\Cref{sec:fullness} proves the structure theorem.
\Cref{sec:remarks} contains remarks and questions, and \cref{sec:firstproof} summarizes the first proof.

\section{Twisted trivalent categories and the statements}\label{sec:setup}

\subsection{Twisted trivalent categories}
We follow \cite{MPS}; see \cite{EGNO} for background on tensor categories.
A \emph{trivalent category} is a nondegenerate pivotal category $\cC$ over $\C$ with a self-dual object $X$ such that
$\dim \cC_n := \dim \mathrm{Hom}(1, X^{\otimes n})$ equals $1,0,1,1$ for $n = 0,1,2,3$, and $\cC$ is generated as a pivotal category by a nonzero map $1 \to X^{\otimes 3}$, the \emph{trivalent vertex}.
Since $\cC_3$ is one-dimensional, the vertex is an eigenvector for rotation by one click, with eigenvalue a cube root of unity.
When the eigenvalue is a primitive cube root of unity $\omega$, the category is called \emph{twisted} \cite[\S7]{MPS}.

In the twisted case we decorate each trivalent vertex in a diagram with a \emph{dot} in one of its three corners.
Moving a dot from one corner to the next one counterclockwise multiplies the diagram by $\omega$:
\begin{equation}\label{eq:dot}
\begin{tikzpicture}[baseline=-3pt,scale=0.8]
\draw (0,0)--(90:0.8) (0,0)--(210:0.8) (0,0)--(330:0.8);
\fill (270:0.28) circle (2pt);
\end{tikzpicture}
\;\cdot\;\omega
\;=\;
\begin{tikzpicture}[baseline=-3pt,scale=0.8]
\draw (0,0)--(90:0.8) (0,0)--(210:0.8) (0,0)--(330:0.8);
\fill (30:0.28) circle (2pt);
\end{tikzpicture}
\qquad\text{(dot moved one corner counterclockwise).}
\end{equation}
The opposite convention exchanges $\omega$ and $\bar\omega$ and gives the complex-conjugate category, which is also the mirror image.
Diagrams are drawn in a disk, with boundary points numbered counterclockwise; a diagram with $n$ boundary points is an \emph{$n$-box diagram}.
Let $\cT$ be the free twisted trivalent category: its morphisms are linear combinations of dotted planar trivalent diagrams up to isotopy, modulo \eqref{eq:dot}.
We normalize the vertex so that the bigon with both dots inside is the identity strand, and write $d$ for the loop value.

\subsection{The relations}
Following \cite[\S7]{MPS}, suppose $\cC$ is twisted trivalent with $\dim\cC_4 = 4$.
Then the two Temperley--Lieb diagrams and the two ``I'' diagrams form a basis of $\cC_4$, and
the square with all dots inward is a combination of them with coefficients forced by inner products: the \emph{square relation} \cite[p.~38]{MPS}.
The triangle with all dots inside is a rotation-invariant element of $\cC_3$, hence zero.
Let $D(n,k)$ be the set of $n$-box diagrams with at most $k$ internal faces, none of size $\le 4$.
At $d = -1$, \cite{MPS} show that $D(5,1)$ is linearly independent ($|D(5,1)| = 11$) and that the $41\times41$ Gram matrix of $D(6,1)$, computed with the square relation alone, has a two-dimensional kernel.
The kernel gives two \emph{six-box relations}, each with $24$ terms.
All the relations are drawn in \cref{fig:relations}.

\begin{figure}[tp]
\centering\small
\begin{align*}
&\begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (0,0)--(90:0.8) (0,0)--(210:0.8) (0,0)--(330:0.8);\fill (30:0.25) circle (1.6pt);\end{tikzpicture} \;=\; \omega\, \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (0,0)--(90:0.8) (0,0)--(210:0.8) (0,0)--(330:0.8);\fill (270:0.25) circle (1.6pt);\end{tikzpicture} \qquad \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (0,0) circle (0.55);\end{tikzpicture} = -1 \qquad \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (-1,0)--(-0.45,0) (0.45,0)--(1,0);\draw (-0.45,0) to[out=60,in=120] (0.45,0) to[out=-120,in=-60] (-0.45,0);\fill (-0.27,0) circle (1.6pt); \fill (0.27,0) circle (1.6pt);\end{tikzpicture} = \begin{tikzpicture}[baseline=-3pt,scale=0.62]\draw (-1,0)--(1,0);\end{tikzpicture} \qquad \begin{tikzpicture}[baseline=-3pt,scale=0.62]\foreach \a in {90,210,330} {\draw (\a:0.42)--(\a:1);}\draw (90:0.42)--(210:0.42)--(330:0.42)--cycle;\foreach \a in {90,210,330} {\fill (\a:0.24) circle (1.6pt);}\end{tikzpicture} = 0 \\[4pt]
&\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.372,0.372)--(0.372,-0.372);
\draw (0.372,-0.372)--(-0.372,-0.372);
\draw (-0.372,-0.372)--(-0.372,0.372);
\draw (-0.372,0.372)--(0.372,0.372);
\draw (0.707,0.707)--(0.372,0.372);
\draw (-0.707,0.707)--(-0.372,0.372);
\draw (-0.707,-0.707)--(-0.372,-0.372);
\draw (0.707,-0.707)--(0.372,-0.372);
\fill (0.252,0.252) circle (1.60pt);
\fill (0.252,-0.252) circle (1.60pt);
\fill (-0.252,-0.252) circle (1.60pt);
\fill (-0.252,0.252) circle (1.60pt);
\end{tikzpicture} = \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707)--(0.000,0.488);
\draw (-0.707,0.707)--(0.000,0.488);
\draw (-0.707,-0.707)--(-0.000,-0.488);
\draw (0.707,-0.707)--(-0.000,-0.488);
\draw (0.000,0.488)--(-0.000,-0.488);
\fill (0.000,0.658) circle (1.60pt);
\fill (-0.000,-0.658) circle (1.60pt);
\end{tikzpicture} + \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707)--(0.488,-0.000);
\draw (-0.707,0.707)--(-0.488,0.000);
\draw (-0.707,-0.707)--(-0.488,0.000);
\draw (0.707,-0.707)--(0.488,-0.000);
\draw (0.488,-0.000)--(-0.488,0.000);
\fill (0.658,-0.000) circle (1.60pt);
\fill (-0.658,0.000) circle (1.60pt);
\end{tikzpicture} - \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707) to[out=225.0,in=315.0,looseness=1.30] (-0.707,0.707);
\draw (-0.707,-0.707) to[out=405.0,in=495.0,looseness=1.30] (0.707,-0.707);
\end{tikzpicture} - \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.707,0.707) to[out=225.0,in=495.0,looseness=1.30] (0.707,-0.707);
\draw (-0.707,0.707) to[out=315.0,in=405.0,looseness=1.30] (-0.707,-0.707);
\end{tikzpicture} \\[6pt]
&\sum_{i=0}^{5}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.604,-0.108);
\draw (0.500,0.866)--(0.000,0.739);
\draw (-0.500,0.866)--(0.000,0.739);
\draw (-1.000,0.000)--(-0.604,-0.108);
\draw (-0.500,-0.866)--(-0.328,-0.631);
\draw (0.500,-0.866)--(0.328,-0.631);
\draw (0.604,-0.108)--(0.000,0.174);
\draw (0.604,-0.108)--(0.328,-0.631);
\draw (0.000,0.739)--(0.000,0.174);
\draw (-0.604,-0.108)--(-0.328,-0.631);
\draw (-0.604,-0.108)--(0.000,0.174);
\draw (-0.328,-0.631)--(0.328,-0.631);
\fill (0.443,-0.162) circle (1.60pt);
\fill (0.000,0.909) circle (1.60pt);
\fill (-0.443,-0.162) circle (1.60pt);
\fill (-0.241,-0.485) circle (1.60pt);
\fill (0.241,-0.485) circle (1.60pt);
\fill (-0.000,0.004) circle (1.60pt);
\end{tikzpicture}\right) + \begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.690,0.000);
\draw (0.500,0.866)--(0.345,0.597);
\draw (-0.500,0.866)--(-0.345,0.597);
\draw (-1.000,0.000)--(-0.690,0.000);
\draw (-0.500,-0.866)--(-0.345,-0.597);
\draw (0.500,-0.866)--(0.345,-0.597);
\draw (0.690,0.000)--(0.345,0.597);
\draw (0.690,0.000)--(0.345,-0.597);
\draw (0.345,0.597)--(-0.345,0.597);
\draw (-0.345,0.597)--(-0.690,0.000);
\draw (-0.690,0.000)--(-0.345,-0.597);
\draw (-0.345,-0.597)--(0.345,-0.597);
\fill (0.520,0.000) circle (1.60pt);
\fill (0.260,0.450) circle (1.60pt);
\fill (-0.260,0.450) circle (1.60pt);
\fill (-0.520,0.000) circle (1.60pt);
\fill (-0.260,-0.450) circle (1.60pt);
\fill (0.260,-0.450) circle (1.60pt);
\end{tikzpicture} - \omega^2\sum_{i=0}^{2}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.594,0.437);
\draw (0.500,0.866)--(0.594,0.437);
\draw (-0.500,0.866)--(-0.099,0.452);
\draw (-1.000,0.000)--(-0.594,-0.437);
\draw (-0.500,-0.866)--(-0.594,-0.437);
\draw (0.500,-0.866)--(0.099,-0.452);
\draw (0.594,0.437)--(-0.099,0.452);
\draw (-0.099,0.452)--(0.099,-0.452);
\draw (-0.594,-0.437)--(0.099,-0.452);
\fill (0.745,0.515) circle (1.60pt);
\fill (-0.031,0.608) circle (1.60pt);
\fill (-0.745,-0.515) circle (1.60pt);
\fill (0.031,-0.608) circle (1.60pt);
\end{tikzpicture}\right) - \omega\sum_{i=0}^{2}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.675,0.296);
\draw (0.500,0.866)--(0.675,0.296);
\draw (-0.500,0.866)--(-0.342,0.312);
\draw (-1.000,0.000)--(-0.675,-0.296);
\draw (-0.500,-0.866)--(-0.675,-0.296);
\draw (0.500,-0.866)--(0.342,-0.312);
\draw (0.675,0.296)--(0.342,-0.312);
\draw (-0.342,0.312)--(-0.675,-0.296);
\draw (-0.342,0.312)--(0.342,-0.312);
\fill (0.819,0.387) circle (1.60pt);
\fill (-0.511,0.331) circle (1.60pt);
\fill (-0.819,-0.387) circle (1.60pt);
\fill (0.511,-0.331) circle (1.60pt);
\end{tikzpicture}\right) \\
&\qquad  + \omega\sum_{i=0}^{5}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.000,0.134);
\draw (0.500,0.866)--(0.000,0.732);
\draw (-0.500,0.866)--(0.000,0.732);
\draw (-1.000,0.000)--(0.000,0.134);
\draw (-0.500,-0.866) to[out=420.0,in=480.0,looseness=1.20] (0.500,-0.866);
\draw (0.000,0.134)--(0.000,0.732);
\fill (-0.128,0.246) circle (1.60pt);
\fill (0.000,0.902) circle (1.60pt);
\end{tikzpicture}\right) - \sum_{i=0}^{2}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.333,0.577);
\draw (0.500,0.866)--(0.333,0.577);
\draw (-0.500,0.866)--(0.333,0.577);
\draw (-1.000,0.000)--(-0.333,-0.577);
\draw (-0.500,-0.866)--(-0.333,-0.577);
\draw (0.500,-0.866)--(-0.333,-0.577);
\fill (0.501,0.606) circle (1.60pt);
\fill (-0.274,-0.737) circle (1.60pt);
\end{tikzpicture}\right) + \sum_{i=0}^{1}\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000) to[out=180.0,in=240.0,looseness=1.20] (0.500,0.866);
\draw (-0.500,0.866) to[out=300.0,in=360.0,looseness=1.20] (-1.000,0.000);
\draw (-0.500,-0.866) to[out=420.0,in=480.0,looseness=1.20] (0.500,-0.866);
\end{tikzpicture}\right)  = 0 \\[6pt]
&\sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.604,-0.108);
\draw (0.500,0.866)--(0.000,0.739);
\draw (-0.500,0.866)--(0.000,0.739);
\draw (-1.000,0.000)--(-0.604,-0.108);
\draw (-0.500,-0.866)--(-0.328,-0.631);
\draw (0.500,-0.866)--(0.328,-0.631);
\draw (0.604,-0.108)--(0.000,0.174);
\draw (0.604,-0.108)--(0.328,-0.631);
\draw (0.000,0.739)--(0.000,0.174);
\draw (-0.604,-0.108)--(-0.328,-0.631);
\draw (-0.604,-0.108)--(0.000,0.174);
\draw (-0.328,-0.631)--(0.328,-0.631);
\fill (0.443,-0.162) circle (1.60pt);
\fill (0.000,0.909) circle (1.60pt);
\fill (-0.443,-0.162) circle (1.60pt);
\fill (-0.241,-0.485) circle (1.60pt);
\fill (0.241,-0.485) circle (1.60pt);
\fill (-0.000,0.004) circle (1.60pt);
\end{tikzpicture}\right) - \sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.675,-0.259);
\draw (0.500,0.866)--(0.342,0.517);
\draw (-0.500,0.866)--(-0.342,0.517);
\draw (-1.000,0.000)--(-0.675,-0.259);
\draw (-0.500,-0.866)--(-0.675,-0.259);
\draw (0.500,-0.866)--(0.675,-0.259);
\draw (0.675,-0.259)--(0.342,0.517);
\draw (0.342,0.517)--(-0.342,0.517);
\draw (-0.342,0.517)--(-0.675,-0.259);
\fill (0.816,-0.353) circle (1.60pt);
\fill (0.512,0.515) circle (1.60pt);
\fill (-0.512,0.515) circle (1.60pt);
\fill (-0.816,-0.353) circle (1.60pt);
\end{tikzpicture}\right) \\
&\qquad  + \sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62,color=red!80!black]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (0.985,-0.174)--(0.220,0.000);
\draw (0.643,0.766)--(0.220,0.000);
\draw (-0.643,0.766)--(-0.220,0.000);
\draw (-0.985,-0.174)--(-0.220,0.000);
\draw (-0.423,-0.906) to[out=425.0,in=475.0,looseness=2.20] (0.423,-0.906);
\draw (0.220,0.000)--(-0.220,0.000);
\fill (0.466,0.110) circle (1.60pt);
\fill (-0.466,0.110) circle (1.60pt);
\end{tikzpicture}\right) + \omega\sum_{i=0}^{5}\zeta^i\rho^i\left(\begin{tikzpicture}[baseline=-3pt,scale=0.62]
\useasboundingbox (-1.10,-1.10) rectangle (1.10,1.10);
\draw (1.000,0.000)--(0.000,0.134);
\draw (0.500,0.866)--(0.000,0.732);
\draw (-0.500,0.866)--(0.000,0.732);
\draw (-1.000,0.000)--(0.000,0.134);
\draw (-0.500,-0.866) to[out=420.0,in=480.0,looseness=1.20] (0.500,-0.866);
\draw (0.000,0.134)--(0.000,0.732);
\fill (-0.128,0.246) circle (1.60pt);
\fill (0.000,0.902) circle (1.60pt);
\end{tikzpicture}\right)  = 0
\end{align*}
\caption{All defining relations of $\Q$, at $d=-1$. In this figure $\zeta = -\omega^2$ (so $\zeta^2=\omega$) and $\rho$ is the counterclockwise rotation by one click. First line: the dot relation, the loop value, the normalization of the bigon, and the vanishing of the triangle. Second line: the square relation. Last two relations: the rotation-invariant six-box relation and the $\zeta$-twisted six-box relation; each has 24 terms. The term drawn in red is the Angry Bird. The figure is taken from \cite{Disc}: the pictures and coefficients were generated from the data used in the computations (the file \texttt{relations.json} of \cref{app:data}), and the expanded forms were checked to agree exactly with it.}
\label{fig:relations}
\end{figure}

\begin{definition}\label{def:Q}
Let $\Prel$ be the quotient of $\cT$ by the following relations:
loop $= -1$; bigon $=$ strand; triangle $=0$; the square relation at $d=-1$; the two six-box relations; and every $1$-box diagram is zero (as in any trivalent category).
\end{definition}

\cite{MPS} show by discharging that these relations suffice to evaluate every closed diagram, so $\Prel_0$ is spanned by the empty diagram, and that
a twisted trivalent category with $d=-1$, $\dim\cC_5 = 11$ and $\dim \cC_6 \le 40$ must be the nondegenerate quotient of $\Prel$.
So \cite[Question~7.10]{MPS}, whether such a category exists, is the question whether $\Prel_0 \ne 0$.

\subsection{The graph}
Let $\G$ be the graph with vertices $1$ and $X_w$, one for each word $w$ in the letters $a,b$; we write $X = X_\emptyset$, and often just $w$ for $X_w$.
Its edges are: $1$--$X$; a loop at every $X_w$; $X_w$--$X_{wa}$ and $X_w$--$X_{wb}$ (the \emph{children} of $X_w$); and $X_{wa}$--$X_{wb}$ (\emph{siblings}).
The \emph{parent} of $X$ is $1$. There are no multiple edges, and $1$ has no loop.
The \emph{depth} is $\dep(1)=0$, $\dep(X_w)=|w|+1$.
So $\G$ is a tree of triangles $\{v,va,vb\}$, each vertex $v\neq1$ lying in two of them; see \cref{fig:fusion}.
Put
\[c(w)=2\#_a(w)+\#_b(w)\in\Z/3,\qquad \la_1=1,\qquad \la_{w}=-\omega^{c(w)}.\]
Then
\begin{equation}\label{eq:eigen}
\sum_{u\sim v}\la_u=-\la_v\qquad\text{for every vertex } v
\end{equation}
(the sum includes $v$ itself when $v$ has a loop): the two children contribute $(\omega^2+\omega)\la_v=-\la_v$, and the parent and the sibling together contribute $-\la_v$
(for $X$ the parent contributes $1=-\la_X$).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.82,
  obj/.style={circle,draw,thick,minimum size=7mm,inner sep=0pt,fill=white,font=\small},
  sm/.style={circle,draw,thick,minimum size=7mm,inner sep=0pt,fill=gray!12,font=\scriptsize},
  dl/.style={font=\scriptsize,text=gray!60!black},
  ed/.style={thick},
  lp/.style={thick,looseness=8}]
\node[obj] (one) at (0,0) {$1$};
\node[obj] (X) at (2.2,0) {$X$};
\node[obj] (Y) at (4.6,1.8) {$Y$};
\node[obj] (Z) at (4.6,-1.8) {$Z$};
\draw[ed] (one)--(X); \draw[ed] (X)--(Y); \draw[ed] (X)--(Z); \draw[ed] (Y)--(Z);
\draw[ed] (X) to[out=65,in=115,lp] (X);
\draw[ed] (Y) to[out=65,in=115,lp] (Y);
\draw[ed] (Z) to[out=-65,in=-115,lp] (Z);
\node[dl] at (0,-0.62) {$1$}; \node[dl] at (2.2,-0.65) {$-1$};
\node[dl] at (3.8,2.05) {$-\omega^2$}; \node[dl] at (3.8,-2.05) {$-\omega$};
\node[sm] (a) at (7.5,3.6) {$-1$};
\node[sm] (b) at (7.5,1.2) {$-\omega$};
\node[sm] (c) at (7.5,-1.2) {$-\omega^2$};
\node[sm] (e) at (7.5,-3.6) {$-1$};
\draw[ed] (Y)--(a); \draw[ed] (Y)--(b); \draw[ed] (Z)--(c); \draw[ed] (Z)--(e);
\draw[ed] (a)--(b); \draw[ed] (c)--(e);
\draw[ed] (a) to[out=65,in=115,lp] (a);
\draw[ed] (e) to[out=-65,in=-115,lp] (e);
\draw[ed] (b) to[out=200,in=250,lp] (b);
\draw[ed] (c) to[out=110,in=160,lp] (c);
\foreach \p/\y/\da/\db in {a/3.6/-\omega/-\omega^2, b/1.2/-1/-\omega^2, c/-1.2/-1/-\omega, e/-3.6/-\omega/-\omega^2} {
  \node[sm] (\p1) at (10.3,\y+0.55) {$\da$}; \node[sm] (\p2) at (10.3,\y-0.55) {$\db$};
  \draw[ed] (\p)--(\p1); \draw[ed] (\p)--(\p2); \draw[ed] (\p1)--(\p2);
  \draw[ed] (\p1) to[out=20,in=-20,lp] (\p1);
  \draw[ed] (\p2) to[out=20,in=-20,lp] (\p2);
  \node at (12.1,\y) {$\cdots$};
}
\foreach \x/\t in {0/0,2.2/1,4.6/2,7.5/3,10.3/4} \node[font=\scriptsize,text=gray] at (\x,5.0) {depth \t};
\end{tikzpicture}
\caption{The fusion graph $\Gamma$ of $\Q$ for $-\otimes X$ (\cref{thm:structure}), through depth $4$. All edges have multiplicity $1$, and every vertex of depth at least $1$ has a loop. Labels are dimensions, written with $e^{i\pi/3} = -\omega^2$ and $e^{-i\pi/3} = -\omega$. The pattern continues: every vertex has two children joined to each other.}
\label{fig:fusion}
\end{figure}

\subsection{Main results}
\begin{theorem}\label{thm:main}
For each primitive cube root of unity $\omega$ the relations of \cref{def:Q} are consistent: $\Prel_0\neq0$.
Consequently the nondegenerate quotient $\Q$ of $\Prel$ is a twisted trivalent category with rotation eigenvalue $\omega$ and loop value $d=-1$, defined over $\QQ(\omega)$,
and by \cite{MPS} it is the unique such category with $\dim\cC_5 = 11$ and $\dim\cC_6\le 40$.
In particular \cite[Question~7.10]{MPS} has an affirmative answer.
\end{theorem}

\begin{theorem}\label{thm:structure}
\begin{enumerate}[label=(\alph*)]
\item The idempotent completion of $\Q$ is semisimple. Its simple objects are indexed by the vertices of $\G$, with $1$ the unit and $X$ the generator, and
\[X_v\otimes X\;\cong\;\bigoplus_{u\sim v}X_u .\]
So $\G$ is the fusion graph of $\Q$ for tensoring with $X$, all multiplicities are $1$, and there are $2^{n-1}$ simple objects of depth $n\ge1$.
\item $\dim X_v=\la_v$: every simple object other than $1$ has dimension $-\omega^{k}$, and the children of an object of dimension $-\omega^k$ have dimensions $-\omega^{k+1}$ and $-\omega^{k+2}$.
\item $\dim\mathrm{Hom}(X^{\otimes a},X^{\otimes b})$ is the number of closed walks of length $a+b$ at the vertex $1$ of $\G$, and
\[
\sum_{n\ge0}\dim\cC_n\,t^n \;=\; \frac{1}{1-t^2\,C(t+t^2)},
\qquad C(x)=\frac{1-\sqrt{1-4x}}{2x}.
\]
Thus $\dim\cC_n = 1,0,1,1,4,11,39,140,533,2089,8404,34475,\dots$, with growth rate $2+2\sqrt2$.
\end{enumerate}
\end{theorem}
\Cref{thm:main} is proved in \cref{sec:closed} and \cref{thm:structure} in \cref{sec:fullness}.
Parts (a), (b) and the formula in (c) were stated as a conjecture in \cite{Disc}; according to Snyder the graph had already been guessed when \cite{MPS} was written.

\section{The state sum}\label{sec:model}

\subsection{Vertex weights}
A \emph{closed $3$-walk} in $\G$ is a triple $(u,v,x)$ of vertices with $u\sim v\sim x\sim u$; equal entries are allowed where there is a loop.
Every closed $3$-walk is constant, or lies in $\{1,X\}$, or lies in a triangle $\{v,va,vb\}$.
For $v=X_w$ put $\rho_v=i\,\omega^{2+c(w)}$, so that $\rho_v^2=\omega/\la_v$.
Define a function $T$ on closed $3$-walks by
\begin{gather}
T(v,x,u)=\omega^{-1}\,T(u,v,x),\qquad T(v,v,v)=0,\label{eq:Trot}\\
T(v,v,u)=\rho_v\quad\text{if $u$ is the parent or the sibling of $v$},\notag\\
T(v,v,va)=-\omega^2\rho_v,\qquad T(v,v,vb)=-\omega\rho_v,\notag\\
T(v,va,vb)=1,\qquad T(v,vb,va)=-\la_v^{-1}.\notag
\end{gather}
Each non-constant closed $3$-walk is a cyclic rotation of exactly one triple on the last three lines, so $T$ is well defined.
All values of $\la$, and all nonzero values of $T$, are twelfth roots of unity.
The weights are self-similar: the map $X_{qv}\mapsto X_{q'v}$ preserves them whenever $c(q)=c(q')$ (\cref{lem:translation}).
They are not symmetric under exchanging the roles of parent and child.

\subsection{State sums}
Let $D$ be an $n$-box diagram.
For $n\ge1$ its boundary points cut the boundary circle into $n$ \emph{arcs}; for $n=0$ the whole boundary circle counts as a single arc.
A \emph{face} of $D$ is a component of the complement of $D$ in the disk.
A \emph{state} of $D$ is a labeling $\sigma$ of the faces by vertices of $\G$ such that the faces on the two sides of any edge have adjacent labels
(a face on both sides of an edge needs a label with a loop).
For labels $\ell=(\ell_0,\dots,\ell_{n-1})$ on the arcs put
\begin{equation}\label{eq:A}
A(D)[\ell]=\sum_{\sigma|_\partial=\ell}\ \prod_{\text{faces }f}\la_{\sigma(f)}^{\chi(f)}\ \prod_{\text{vertices}}T(\sigma(c_0),\sigma(c_1),\sigma(c_2)),
\end{equation}
where $\chi(f)$ is the Euler characteristic of the face ($1$ for a disk), and $c_0,c_1,c_2$ are the faces at the three corners
of the vertex, read clockwise starting from the dotted corner.
If two arcs lie in the same face then $A(D)[\ell]=0$ unless their labels agree; and $A(D)[\ell]=0$ unless $\ell$ is a closed walk in $\G$.
The sum is finite because the label of a face adjacent to a labeled face is one of at most five vertices.
The dot rule \eqref{eq:dot} holds: moving the dot counterclockwise replaces $(c_0,c_1,c_2)$ by $(c_2,c_0,c_1)$, and
$T(c_2,c_0,c_1)=\omega\,T(c_0,c_1,c_2)$ by \eqref{eq:Trot}. So $A$ is defined on $\cT$.

This is an unshaded version of the graph planar algebra of Jones \cite{JonesGPA}, for the graph $\G$ with weight $\la$ and in a normalization without square roots, together with the element $T$ of its $3$-box space.
(See \cite{Jones} for planar algebras, \cite{Burstein} for graph planar algebras of infinite graphs, and \cite{CHPS,GMPPS} for the versions attached to module categories.)
We do not use the general theory; the following lemma is all we need.

\begin{lemma}[gluing]\label{lem:glue}
Let $D$ be obtained by gluing diagrams $D_1,D_2$ along some intervals of their boundaries, matching boundary points. Then
\[A(D)[\ell]=\sum_{\ell'}A(D_1)[\ell,\ell']\,A(D_2)[\ell,\ell']\prod_{\text{glued intervals }j}\la_{\ell'_j}^{-1},\]
the sum being over the labels $\ell'$ of the glued intervals.
The same holds for inserting $D_2$ into an internal disk of an annular diagram $D_1$; if $D_2$ is a $0$-box diagram its boundary circle is one glued interval.
\end{lemma}
\begin{proof}
States of $D$ correspond to pairs of states agreeing on the glued intervals.
Each face $f$ of $D$ is a union of faces $f_i$ of the two pieces, glued along the intervals lying in $f$, so $\chi(f)=\sum\chi(f_i)-\#\{\text{glued intervals in } f\}$.
The vertex weights are unchanged.
\end{proof}
Consequently, if $\sum_ic_iA(D_i)[\ell]=0$ for all $\ell$, the same holds for the $D_i$ inserted into any larger diagram: the relations satisfied by $A$ form a planar ideal.
For a closed diagram $G$ and a vertex $u$ define
\begin{equation}\label{eq:Zu}
Z_u(G)=\la_u^{-1}A(G)[u].
\end{equation}
For connected $G$ the boundary face is an annulus, so $Z_u(G)=\la_u^{-1}\sum\prod_{f\ne f_\infty}\la\prod T$, and in spherical terms
$Z_u(G)=\la_u^{-2}\sum_{\sigma(f_0)=u}\prod_{\text{all } f}\la_{\sigma(f)}\prod T$ for any face $f_0$ of $G$ drawn on the sphere.
$Z_u(\emptyset)=1$, and by \eqref{eq:eigen} $Z_u(\text{loop})=\sum_{v\sim u}\la_v/\la_u=-1$.

\subsection{Action on paths}
For a path $p=(p_0,\dots,p_k)$ in $\G$ put $N(p)=\prod_{j=0}^k\la_{p_j}$.
Let $x\in\mathrm{Hom}_{\cT}(X^{\otimes a},X^{\otimes b})$, drawn in a rectangle with $a$ points on the bottom and $b$ on top, and let $s,t$ be vertices.
Define a linear map $\Phi_s(x)$ from the space with basis the paths of length $a$ from $s$ to $t$ to the space with basis the paths of length $b$ from $s$ to $t$ by
\begin{equation}\label{eq:O}
\langle p'|\,\Phi_{s}(x)\,|p\rangle=A(x)[p',p]\,/\,N(p'),
\end{equation}
where the left and right sides of the rectangle are labeled $s$ and $t$, the arcs on top by the interior vertices of $p'$, and those on the bottom by the interior vertices of $p$.
Stacking $x\colon X^{\otimes b}\to X^{\otimes c}$ on $y\colon X^{\otimes a}\to X^{\otimes b}$ glues along the $b+1$ intervals of the common edge,
whose labels are the vertices of a path $q$ of length $b$. So by \cref{lem:glue}
$A(xy)[p',p]=\sum_qA(x)[p',q]A(y)[q,p]/N(q)$, that is, $\Phi_s(xy)=\Phi_s(x)\Phi_s(y)$.
Also $A(\mathrm{id})[p',p]=\delta_{p',p}N(p)$, so $\Phi_s(\mathrm{id})=\mathrm{id}$,
and $\Phi_s(x\otimes\mathrm{id}_X)$ acts as $\Phi_s(x)$ on all but the last step of a path.

We write $\Phi=\Phi_1$, $P_n(v)$ for the set of paths of length $n$ from $1$ to $v$, and
\[A_{a,b}=\bigoplus_v\mathrm{Hom}\bigl(\C^{P_a(v)},\C^{P_b(v)}\bigr),\qquad A_n=A_{n,n}.\]
So $\Phi$ is a functor from $\cT$ to the category with objects $n\ge0$ and morphisms $A_{a,b}$, and $A_n$ is the path algebra of $\G$ based at $1$.
Closing up the strands of $x\in\mathrm{End}(X^{\otimes n})$ forces the top and bottom paths to agree and gives, again by \cref{lem:glue},
\begin{equation}\label{eq:tr}
Z_1(\mathrm{tr}(x))=\sum_v\la_v\,\mathrm{Tr}\bigl(\Phi(x)|_{P_n(v)}\bigr).
\end{equation}

\section{The relations hold}\label{sec:relations}

\begin{lemma}[translation]\label{lem:translation}
For a word $q$ let $\mathcal D(q)=\{X_{qv}:v\ne\emptyset\}$, and let $\mathcal D(1)$ be the set of all $X_w$.
If $c(q)=c(q')$, then $\tau\colon X_{qv}\mapsto X_{q'v}$ is an isomorphism of the induced subgraphs on $\mathcal D(q)$ and $\mathcal D(q')$, and it preserves $\la$ and the values of $T$
on all closed $3$-walks inside $\mathcal D(q)$.
\end{lemma}
\begin{proof}
The definitions of $\la$, $\rho$ and $T$ involve only $c$ and the relations parent, sibling and child, and no closed $3$-walk inside $\mathcal D(q)$ involves $q$.
\end{proof}

\begin{theorem}\label{thm:relations}
For each of the following relations $\sum_i c_iD_i=0$ and every labeling $\ell$ of the boundary arcs, $\sum_ic_iA(D_i)[\ell]=0$:
\begin{enumerate}[label=(\alph*)]
\item bigon $=$ strand;\quad \textup{(b)} triangle $=0$;\quad \textup{(c)} the square relation;\quad \textup{(d)} the two six-box relations.
\end{enumerate}
Moreover \textup{(e)} $Z_u(\text{loop})=-1$ for every $u$, and \textup{(f)} $A(\text{tadpole})=0$, where the tadpole is the $1$-box diagram with one vertex.
\end{theorem}
\begin{proof}
(e) was noted after \eqref{eq:Zu}.
(f): the tadpole with outer label $u$, which must have a loop, has state sum a nonzero multiple of
$\sum_{z\sim u,\,z\neq u}\la_zT(u,u,z)=\rho_u\la_u\bigl(-1-\omega^2\cdot\omega^2-\omega\cdot\omega\bigr)=0$; for $u=X$ the sum is $\rho_X(1+\omega+\omega^2)=0$.

For (a)--(d) we reduce to finitely many labelings.
Every diagram occurring in (a)--(d) has at most one internal face, and that face shares an edge with a boundary face.
So an \emph{instance} (a relation together with a closed walk $\ell$) involves only labels in the closed neighborhood $H(\ell)$ of $\ell$ in $\G$, which is connected.
Suppose $1\notin H(\ell)$, let $p$ be a vertex of $H(\ell)$ of least depth, and let $q$ be its parent.
A path in $\G$ from $p$ that leaves $\mathcal D(q)$ must pass through $q$, which has smaller depth, so $H(\ell)\subset\mathcal D(q)$.
By \cref{lem:translation} the instance for $\ell$ equals the instance for $\tau\ell$, where $\tau$ is the translation to $q'\in\{\emptyset,b,a\}$ with $c(q')=c(q)$ (and $\tau=\mathrm{id}$ if $q=1$).
So we may assume that $p$ has depth at most $3$.
If $1\in H(\ell)$ then $\ell$ contains $1$ or $X$.
In all cases some label of $\ell$ has depth at most $4$, and every other label is within distance $\lfloor n/2\rfloor\le3$ of it, where $n\le6$ is the length of $\ell$.
So it suffices to consider closed walks whose labels have word length at most $6$ and whose shallowest label has depth at most $4$.

For these walks the identities were verified by computer, in exact arithmetic in $\Z[\zeta_{12}]$: each state contributes an Eisenstein integer times a twelfth root of unity.
The numbers of walks are $91$ for (a), $330$ for (b), $1439$ for (c), and $27{,}634$ for each of the two relations in (d).
\end{proof}

\subsection{Pentapents and hexapents}\label{sec:pentapent}
The relations of \cref{thm:relations} remove internal faces of size at most $4$.
To evaluate closed diagrams one also has to simplify a pentagon next to a pentagon or to a hexagon.
A \emph{pentapent} is a $6$-box diagram consisting of two pentagons sharing an edge; it has $8$ vertices.
A \emph{hexapent} is a $7$-box diagram consisting of a hexagon and a pentagon sharing an edge; it has $9$ vertices.
A \emph{pentafork} is a $6$-box diagram consisting of a pentagon one of whose five legs ends in a trivalent vertex, the \emph{fork}.
Let $\rho$ be the rotation of $n$-box diagrams by one click, so that $\rho^n=\mathrm{id}$.
The second six-box relation of \cref{fig:relations} is a relation between the six pentaforks and diagrams without internal faces: it has the form
\begin{equation}\label{eq:pentafork}
\sum_{i=0}^5\zeta^i\rho^i(F)\;=\;x_0,\qquad x_0\in\mathrm{span}\,D(6,0),\qquad\zeta=-\omega^2,
\end{equation}
where $F$ is a pentafork, and the diagrams in $D(6,0)$ have at most $4$ vertices.

A \emph{planar ideal} $I$ of $\cT$ is a family of subspaces $I_n$ of the spaces of $n$-box diagrams that is closed under gluing with arbitrary diagrams.
The following lemma is \cite[Lemma~6.23]{MPS}, whose proof is adapted to the twisted case in the proof of \cite[Proposition~7.7]{MPS}.
We give the argument in full, because it replaces what would otherwise be the largest part of the computer check.

\begin{lemma}\label{lem:pentapent}
Let $I$ be a planar ideal of $\cT$ containing the triangle, the square relation and the relation \eqref{eq:pentafork}.
Then every pentapent is congruent modulo $I$ to a combination of $6$-box diagrams with at most $6$ vertices,
and every hexapent is congruent modulo $I$ to a combination of $7$-box diagrams with at most $7$ vertices.
The coefficients can be taken in $\QQ(\omega)$.
\end{lemma}
\begin{proof}
Let $J\subseteq\cT_6$ be the sum of $I_6$ and the span of the $6$-box diagrams with at most $6$ vertices. It is invariant under $\rho$.
A diagram with an internal triangle lies in $I$, wherever its dots are, and by the square relation a $6$-box diagram with $8$ vertices and an internal square lies in $J$.

Let $h$ be the operation of gluing an ``H'' onto the boundary points $0$ and $1$ of a $6$-box diagram:
each of the two points is joined to a new trivalent vertex, the two new vertices are joined by an edge, and their remaining legs are the new boundary points $0$ and $1$.
This turns the boundary face between the two points into an internal face.
Apply $h$ to \eqref{eq:pentafork}; the result lies in $I$.
The right-hand side becomes a combination of diagrams with at most $6$ vertices.
A pentafork has six boundary faces: one between the two prongs of the fork, two between a prong and a leg of the pentagon, and three between two legs of the pentagon.
Accordingly, $h(\rho^iF)$ has an internal triangle for one value $i=a$; it has an internal square for three values of $i$;
and for $i=a\pm1$ the new face is a pentagon sharing one edge with the old one, so $h(\rho^{a\pm1}F)$ are pentapents.
In one of these two pentapents the new pentagon carries the boundary points $0,1,2$ and in the other the points $5,0,1$, so as plane graphs they differ by a rotation by one click.
Thus, writing $P=h(\rho^{a+1}F)$, we have $h(\rho^{a-1}F)=\omega^k\rho^{\pm1}(P)$ for some $k$ and one of the two signs, and
\[\zeta^{a+1}P+\zeta^{a-1}\omega^k\rho^{\pm1}(P)\in J,\qquad\text{that is,}\qquad \rho^{\pm1}(P)\equiv c\,P \pmod J,\quad c=-\zeta^2\omega^{-k}=-\omega^{1-k}.\]
So $c$ is minus a cube root of unity, and $c^3=-1$.
Since $J$ is invariant under $\rho$, it follows that $\rho^{\pm3}(P)\equiv-P$.
On the other hand $\rho^3$ maps the plane graph of a pentapent to itself, so $\rho^3(P)=\varepsilon P$ with $\varepsilon$ a power of $\omega$; and $\varepsilon^2=1$ because $\rho^6=\mathrm{id}$, so $\varepsilon=1$.
Hence $2P\in J$, and $P\in J$.
A pentapent is isotopic to its mirror image, so every pentapent is of the form $\omega^j\rho^i(P)$, and lies in $J$.

For the hexapent let $J'\subseteq\cT_7$ be the sum of $I_7$ and the span of the $7$-box diagrams with at most $7$ vertices.
A $7$-box diagram with $9$ vertices lies in $J'$ if it has an internal square, or, by what we have just shown, if it has two internal pentagons sharing exactly one edge.
Let $h'$ be the following operation from $6$-box diagrams to $7$-box diagrams: attach a trivalent vertex to the boundary point $1$, and then glue an H onto the boundary point $0$ and the first of the two new legs.
Now the new internal face has one more side than before.
So $h'(\rho^aF)$ has an internal square, the three diagrams which had squares now have two pentagons sharing one edge,
and $H=h'(\rho^{a+1}F)$ and $h'(\rho^{a-1}F)$ are hexapents, which again differ by a rotation by one click.
As before, $\rho^{\pm1}(H)\equiv c'H\pmod{J'}$, where $c'$ is minus a cube root of unity.
Since $\rho^7=\mathrm{id}$ and $c'^6=1$ we get $H\equiv c'^7H=c'H$, and $c'\neq1$.
Hence $H\in J'$.
A hexapent is isotopic to its mirror image, so every hexapent is of the form $\omega^j\rho^i(H)$.

All the relations used have coefficients in $\QQ(\omega)$, so the argument can be carried out over that field.
\end{proof}

The proof only uses the form of \eqref{eq:pentafork}, not the positions of the dots.
A short script, which manipulates dotted diagrams and uses no state sums, confirms each of its statements from the data, and finds $c=c'=-1$ (\cref{app:data}).

\begin{corollary}\label{cor:pentapent}
For every pentapent $P$ there is a combination $x_P$ of $6$-box diagrams with at most $6$ vertices such that $A(P)=A(x_P)$,
and for every hexapent $H$ there is a combination $x_H$ of $7$-box diagrams with at most $7$ vertices such that $A(H)=A(x_H)$.
\end{corollary}
\begin{proof}
By \cref{lem:glue} the combinations $x$ of diagrams with $A(x)=0$ form a planar ideal, and by \cref{thm:relations} it contains the triangle, the square relation and \eqref{eq:pentafork}.
\end{proof}

\begin{remark}\label{rem:checks}
The computation in the proof of \cref{thm:relations} takes about twelve seconds.
We also made the following redundant checks.
\begin{enumerate}[label=(\roman*)]
\item The companion paper \cite{Disc} contains explicit forms of the reductions of \cref{cor:pentapent}: a \emph{pentapent rule}, which writes a pentapent as a combination of $31$ diagrams in $D(6,1)$,
and a \emph{hexapent rule}, which writes a hexapent as a combination of $117$ diagrams in $D(7,1)$, with coefficients in $\Z[\omega]$.
We verified directly, as in the proof of \cref{thm:relations}, that both hold in the model ($27{,}634$ and $123{,}985$ closed walks; about two minutes).
This confirms \cref{cor:pentapent} without using \cref{lem:pentapent}.
\item We ran all of these checks over all closed walks with labels of word length at most $6$, without the restriction on the shallowest label
($507$, $1642$, $6047$, $88{,}434$ and $351{,}569$ walks of lengths $2,3,4,6,7$), again with no violations.
\item An independent program, written from a specification of the model without access to our code, reproduced the numbers of walks and the vanishing in \cref{thm:relations} and in \textup{(i)}, modulo two small primes; see \cref{app:data} and the section on how this paper was written.
\end{enumerate}
\end{remark}

\section{Closed diagrams and existence}\label{sec:closed}

An \emph{internal bridge} of an open diagram is an edge whose removal cuts off a nonempty part with no boundary points.
An internal face is one that does not meet the boundary of the disk.

\begin{lemma}[reduction of $2$-box diagrams]\label{lem:twobox}
Let $B$ be a $2$-box diagram, not the strand, all of whose components meet the boundary. Then $B$ has
an internal bridge, or an internal face of size $2$, $3$ or $4$, or two internal faces of sizes $\{5,5\}$ or $\{5,6\}$ sharing exactly one edge.
\end{lemma}
\begin{proof}
This is a statement about the underlying plane graph; dots play no role.
The argument is a variant of the discharging arguments of \cite[\S6]{MPS}.
We induct on the number of vertices, and suppose that $B$ has no internal bridge.

\emph{$B$ is connected and its two legs end at different vertices.}
A component meeting only one boundary point has a vertex, and its leg is an internal bridge.
If both legs end at the same vertex, the third edge there is an internal bridge.

Let $\hat G$ be the closed plane graph obtained by joining the two boundary points by an edge $\hat e$ outside the disk.
It is connected and cubic, and it has no bridge: $\hat e$ is not one because $B$ is connected, and for any other bridge the side not containing $\hat e$ has no boundary point, so it would be an internal bridge of $B$.
A bridgeless cubic graph has no cut vertex, since at a cubic cut vertex some component is attached by a single edge.
Hence every face of $\hat G$ is bounded by a simple cycle, there is no face of size $1$, two faces sharing a vertex share an edge there,
and the faces of $\hat G$ are the internal faces of $B$ together with two distinct faces $f_L,f_R$ on the two sides of $\hat e$.

\emph{Discharging.}
Suppose $B$ has no internal face of size at most $4$ and no two adjacent internal faces of sizes $\{5,5\}$ or $\{5,6\}$.
Give each face the charge $6-|f|$; the total is $12$ by Euler's formula.
Let each internal pentagon send $\frac15$ across each of its edges.
Afterwards internal pentagons and internal hexagons have charge $0$.
An internal face of size $k\ge7$ receives at most $\lfloor k/2\rfloor/5$, because the faces across two consecutive sides are distinct and adjacent to each other,
so they are not both internal pentagons; its charge is at most $6-k+k/10<0$.
The face $f_L$ receives nothing across $\hat e$, so its charge is at most $6-|f_L|+(|f_L|-1)/5\le5$, and likewise for $f_R$.
The total is then at most $10<12$, a contradiction.

So $B$ has an internal face of size $2,3,4$, or two adjacent internal faces $F_1,F_2$ of sizes $\{5,5\}$ or $\{5,6\}$.
If these share exactly one edge we are done.
Otherwise they share two edges $e_1\ne e_2$, and a simple closed curve through $F_1$ and $F_2$ crossing the graph only at $e_1,e_2$ bounds a disk $\Delta$ not containing $\hat e$.
The legs of $B$ are not $e_1,e_2$, since they border $f_L$ and $f_R$, so the end vertices of the legs lie outside $\Delta$; and $\Delta$ contains a vertex, since otherwise $e_1=e_2$.
The part $B'$ of $B$ inside $\Delta$ is a $2$-box diagram with fewer vertices, not a strand; each of its components meets $\partial\Delta$ because $B$ is connected,
and an internal bridge of $B'$ would be one of $B$.
By induction $B'$ has a small internal face or two internal faces as in the statement, and its internal faces are internal faces of $B$.
\end{proof}

\begin{lemma}\label{lem:small}
For every closed diagram $G$, $Z_u(G)$ is independent of $u$; we write $Z(G)$ for the common value.
For every $1$-box diagram $D$, $A(D)=0$.
For every $2$-box diagram $B$ there is a scalar $c_B$ with $A(B)=c_BA(\text{strand})$.
\end{lemma}
\begin{proof}
Let $S_N$ be the statement of the lemma for diagrams with at most $N$ vertices.
$S_0$ holds by \cref{thm:relations}(e): a closed diagram without vertices is a union of loops, a $2$-box diagram without vertices is a strand and loops, and there is no $1$-box diagram without vertices.
Assume $S_{N-1}$.

\emph{$1$-box, $N$ vertices.}
Closed components contribute constants by $S_{N-1}$, so assume $D$ is connected, and let $v_0$ be the vertex at the boundary point.
If its other two edges coincide, $D$ is the tadpole and $A(D)=0$.
Otherwise $D$ is the trivalent vertex with a $2$-box diagram with $N-1$ vertices attached to two of its legs, so by $S_{N-1}$ and \cref{lem:glue}
$A(D)$ is a multiple of $A(\text{tadpole})=0$.

\emph{$2$-box, $N$ vertices, every component meeting the boundary.}
Apply \cref{lem:twobox}.
If there is an internal bridge, the part it cuts off is a $1$-box diagram with fewer than $N$ vertices:
the other end of the bridge is a vertex outside it, or a boundary point, in which case the second boundary point lies on another component, which has a vertex.
So $A(B)=0$ by $S_{N-1}$.
Otherwise replace the small face using \cref{thm:relations}(a)--(c), or the two faces using \cref{cor:pentapent}, inside $B$; by \cref{lem:glue} this does not change $A(B)$, and every term has fewer vertices.
(A small face agrees with the left-hand side of the corresponding relation up to the positions of the dots, which only change it by a power of $\omega$.)

\emph{Closed, $N$ vertices.}
If $G$ is connected, cut an edge to get a $2$-box diagram $B$ with $N$ vertices, all of whose components meet the boundary;
then $A(G)[u]=c_BA(\text{loop})[u]$ and $Z_u(G)=-c_B$.
If $G$ is disconnected, an innermost component $G'$ lies in a face of the rest $G''$, and by \cref{lem:glue} $A(G)=Z(G')A(G'')$; induct on the number of components.

\emph{$2$-box, $N$ vertices, general.}
Components not meeting the boundary are closed diagrams with at most $N$ vertices; they contribute constants by the previous case, and what remains is covered above.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{lem:glue}, \cref{thm:relations} and \cref{lem:small}, the state sum $A$ vanishes on the planar ideal of $\cT$ generated by the relations of \cref{def:Q},
including all $1$-box diagrams.
So $Z$ is a linear functional on $\Prel_0$, and $Z(\emptyset)=1$. Hence $\Prel_0\ne0$.

Let $\Q$ be the quotient of $\Prel$ by the morphisms that are negligible for $Z$.
It is a nondegenerate pivotal category generated by a vertex with rotation eigenvalue $\omega$, with $d=-1$.
The reductions of \cref{thm:relations} and \cref{cor:pentapent} have coefficients in $\QQ(\omega)$, so by the proof of \cref{lem:small} $Z$ takes values in $\QQ(\omega)$, and $\Q$ is defined over $\QQ(\omega)$.
(In fact $Z$ takes values in $\Z[\omega]$, since by \eqref{eq:Zu} it is also a sum of twelfth roots of unity.)
That $\dim\cC_n=1,0,1,1$ for $n\le3$, $\dim\cC_5=11$ and $\dim\cC_6=39$ is part of \cref{thm:structure}(c), proved in the next section;
for these small values it can also be read off directly from ranks of state sums (\cref{rem:ranks}).
Uniqueness is \cite[\S7]{MPS}.
\end{proof}

\begin{remark}\label{rem:crosscheck}
By \cref{thm:relations}, \cref{lem:small} and \cref{rem:checks}(i), the functional $Z$ is invariant under every move of the rewriting system of \cite{Disc} (loop removal, bridges, small faces, and the pentapent and hexapent rules).
So it coincides with the partition function defined there, and reproves that the latter is well defined.
As a check on conventions we compared the two directly on several hundred closed graphs, including the dodecahedron and the fullerene $C_{24}$, computing the state sum at several base labels $u$.
\end{remark}

\section{Fullness and the structure of \texorpdfstring{$\Q$}{Q}}\label{sec:fullness}

From now on $\Q$ is the quotient of $\cT$ by the morphisms negligible for $Z$, and $\Phi$, $P_n(v)$, $A_{a,b}$, $A_n$ are as in \cref{sec:model}.

\begin{lemma}\label{lem:paths}
For $v\ne1$, $P_k(v)\neq\emptyset$ if and only if $k\ge \dep(v)$; and $P_k(1)\neq\emptyset$ if and only if $k=0$ or $k\ge2$.
If $\dep(v)=k$ then $P_k(v)=\{\gamma_v\}$, the geodesic.
If $\dep(v)=n\ge2$, with parent $P$ and sibling $\tilde v$, then
\[P_{n+1}(v)=\{(\gamma_v,v)\}\ \cup\ \{(\alpha,v):\alpha\in P_n(P)\}\ \cup\ \{(\gamma_{\tilde v},v)\}.\]
\end{lemma}
\begin{proof}
A step changes the depth by $-1$, $0$ or $+1$, and only the unit lacks a loop.
The last step of a path in $P_{n+1}(v)$ comes from a neighbor $m$ of $v$ with $P_n(m)\ne\emptyset$, so $m\in\{v,P,\tilde v\}$.
\end{proof}

The proof of fullness follows the pattern of the analysis of the Temperley--Lieb algebras by Jones and Wenzl \cite{JonesIndex,Wenzl,GHJ}:
the ideal generated by the Jones projection accounts for the blocks that were already present two steps earlier, and the new blocks have to be produced by hand.
For the latter we use three local facts about the four diagrams $g$ in $D(4,0)$ (the two Temperley--Lieb diagrams and the two ``I'' diagrams), read as elements of $\mathrm{End}(X^{\otimes 2})$.
Write $O_g(s,t)$ for the matrix \eqref{eq:O} of $g$ on the paths $s\to m\to t$ of length two.
For a vertex $v\ne 1,X$ let $P$ be its parent and $\tilde v$ its sibling.
\begin{itemize}[leftmargin=3.2em]
\item[(L0)] The $4\times4$ matrix $\bigl(O_g(1,t)[X,X]\bigr)_{g;\,t\in\{1,X,a,b\}}$ is nonsingular.
\item[(L1)] For each of the entries $[v,P]$, $[P,v]$, $[v,\tilde v]$, $[\tilde v,v]$ of $O_g(P,v)$ there is a $g$ for which it is nonzero.
\item[(L2)] The following vectors, over all $g,g'$, span $\C^4$:
\begin{gather*}
\bigl(O_g(P,v)[v,v],\ O_g(P,\tilde v)[v,v],\ O_g(P,va)[v,v],\ O_g(P,vb)[v,v]\bigr),\\
\bigl(O_g(P,v)[v,P]\,O_{g'}(P,v)[P,v],\ \ O_g(P,\tilde v)[v,P]\,O_{g'}(P,\tilde v)[P,v],\ 0,\ 0\bigr).
\end{gather*}
\end{itemize}
These quantities do not change if the bases of paths are rescaled, and by \cref{lem:translation} they depend only on the type of $v$, so it suffices to take $v$ of word length $1$, $2$, $3$ ($14$ cases).
They were verified by computer in exact arithmetic in $\QQ(\zeta_{12})$.
For instance, in (L0) the rung (an ``I'' diagram turned sideways) acts on the paths $(1,X,t)$, $t=1,X,a,b$, by the scalars $\omega$, $0$, $-1$, $-\omega^2$ for a suitable choice of dots.

\begin{theorem}\label{thm:full}
$\Phi\colon\mathrm{End}_{\cT}(X^{\otimes n})\to A_n$ is surjective for every $n\ge0$.
\end{theorem}
\begin{proof}
For $n=0,1$, $A_n=\C$.
Assume the statement for some $n\ge1$, and let $B\subseteq A_{n+1}$ be the image of $\mathrm{End}(X^{\otimes n+1})$ under $\Phi$.
Then $B\supseteq A_n\otimes1$, and $B$ contains $\hat g=\Phi(\mathrm{id}_{n-1}\otimes g)$ for $g\in\mathrm{End}(X^{\otimes2})$, which acts on the last two steps of a path by $O_g$.
For paths $p,p'$ with the same endpoint let $E_{p,p'}$ be the matrix unit, and $E_p=E_{p,p}$; for $\alpha,\beta\in P_n(m)$, $E_{\alpha,\beta}\otimes1=\sum_{t\sim m}E_{(\alpha,t),(\beta,t)}$.

\emph{Step 1: blocks $v$ with $P_{n-1}(v)\neq\emptyset$.}
Let $e=\Phi(\mathrm{id}_{n-1}\otimes\cup\cap)$.
By \eqref{eq:O}, $e$ sends $(\pi,s\to m\to t)$ to $\delta_{s,t}$ times a nonzero multiple of $\sum_{m'\sim s}\kappa_{m'}(\pi,s\to m'\to s)$, with all $\kappa_{m'}\ne0$.
Take $\pi\in P_{n-1}(v)$, neighbors $m,m'$ of $v$, $\alpha\in P_n(m)$ and $\beta\in P_n(m')$.
Then $(E_{\alpha,(\pi,m)}\otimes1)\,e\,(E_{(\pi,m'),\beta}\otimes1)$ is a nonzero multiple of $E_{(\alpha,v),(\beta,v)}$.
Every path in $P_{n+1}(v)$ has the form $(\alpha,v)$, so the whole block $v$ lies in $B$.
Let $z\in B$ be the sum of the units of these blocks.
By \cref{lem:paths} the remaining blocks are those of depth $n$ and $n+1$, and the block $1$ when $n=2$.

\emph{Step 2: $n=1$.}
$A_2\cong\C^4$, with basis the paths $(1,X,t)$, $t\in\{1,X,a,b\}$, and (L0) says that $\Phi(\mathrm{End}(X^{\otimes2}))=A_2$.

\emph{Step 3: $n\ge2$, blocks of depth $n$ and $n+1$.}
Let $\dep(v)=n$, with $P,\tilde v$ as above, and put $p_1=(\gamma_v,v)$, $p_2=(\gamma_P,P,v)$, $p_3=(\gamma_{\tilde v},v)$; these three paths share the prefix $\gamma_P$.
The neighbors of $v$ are $v,P,\tilde v,va,vb$, and the block $P$ is covered by Step 1, so
\[x_v:=(E_{\gamma_v}\otimes1)(1-z)=E_1+E_2+E_3+E_4,\]
the rank-one idempotents at the paths $(\gamma_v,v)$, $(\gamma_v,\tilde v)$, $(\gamma_v,va)$, $(\gamma_v,vb)$, which lie in four different blocks.
Similarly $y:=(E_{(\gamma_P,P)}\otimes1)(1-z)$ is the sum of the idempotents at $(\gamma_P,P,v)$ and $(\gamma_P,P,\tilde v)$
(plus, when $n=2$, the idempotent at $(1,X,X,1)$; it lies in the block $1$, while every summand of $x_v$ lies in a block of depth $2$ or $3$, so it is killed in the products below).
For $g,g'$ as above,
\[x_v\hat gx_v=\sum_{i=1}^4d_i(g)E_i,\qquad x_v\hat g\,y\,\hat g'x_v=q_1(g,g')E_1+q_2(g,g')E_2,\]
and $(d_i(g))_i$ and $(q_1,q_2,0,0)$ are exactly the vectors in (L2).
Hence $E_1,\dots,E_4\in B$.
In particular the units $E_3,E_4$ of the one-dimensional blocks $va,vb$ are in $B$, which covers all blocks of depth $n+1$.
Applying the same to $\tilde v$ gives $E_{p_3}\in B$.
Now $E_{p_1}\hat g\,y$ is $O_g(P,v)[v,P]\,E_{p_1,p_2}$, so by (L1) $E_{p_1,p_2}\in B$, likewise $E_{p_2,p_1}$, and hence $E_{p_2}$.
For $\alpha,\beta\in P_n(P)$, $E_{p_2}(E_{(\gamma_P,P),\beta}\otimes1)=E_{p_2,(\beta,v)}$, and similarly on the other side;
and $E_{p_1}\hat gE_{p_3}=O_g(P,v)[v,\tilde v]E_{p_1,p_3}$ is nonzero for some $g$ by (L1), and likewise in the other order.
By \cref{lem:paths} these matrix units generate the whole block $v$.

\emph{Step 4.}
If $n=2$, the block $1$ of $A_3$ is one-dimensional and its unit is $1$ minus the units of all other blocks.
So $B=A_{n+1}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:structure}]
\emph{Endomorphisms.}
By \eqref{eq:tr}, $Z(\mathrm{tr}(xy))=\sum_v\la_v\mathrm{Tr}(\Phi(x)\Phi(y)|_v)$ for $x,y\in\mathrm{End}(X^{\otimes n})$.
This bilinear form on $A_n$ is nondegenerate because every $\la_v$ is nonzero, and $\Phi$ is onto $A_n$, so $x$ is negligible if and only if $\Phi(x)=0$.
Thus $\mathrm{End}_{\Q}(X^{\otimes n})\cong A_n$.

\emph{Adjacent levels.}
For $n\ge1$ let $Y_n=\mathrm{id}_{n-1}\otimes Y$ and $Y_n^*=\mathrm{id}_{n-1}\otimes Y^*$, where $Y\colon X\to X\otimes X$ and $Y^*\colon X\otimes X\to X$ are the vertex.
By \eqref{eq:O}, $\Phi(Y_n)$ sends $(\pi,s\to t)$ to $\sum_m\kappa(s,m,t)(\pi,s\to m\to t)$, where $\kappa(s,m,t)$ is a nonzero multiple of a value of $T$ on a rotation of $(s,m,t)$,
hence nonzero whenever $(s,m,t)$ is a non-constant closed $3$-walk; similarly for $\Phi(Y_n^*)$ in the other direction.
For any step $s\to t$ of a path from $1$ such an $m$ exists: $m=t$ if $s\ne t$ and $t\neq1$; $m=s$ if $t=1$; any other neighbor of $s$ if $s=t$.
So $\Phi(Y_n)$ and $\Phi(Y_n^*)$ have a nonzero component in every block $v$ with $P_n(v)\ne\emptyset$, and since $A_n$ and $A_{n+1}$ are in the image of $\Phi$,
$\Phi$ maps $\mathrm{Hom}(X^{\otimes n},X^{\otimes n+1})$ onto $A_{n,n+1}$ and $\mathrm{Hom}(X^{\otimes n+1},X^{\otimes n})$ onto $A_{n+1,n}$.
(For $n=0$ both $A_{0,1}$ and $A_{1,0}$ are zero.)
For $x\colon X^{\otimes n}\to X^{\otimes n+1}$ and $y$ in the other direction, $Z(\mathrm{tr}(xy))=\sum_v\la_v\mathrm{Tr}(\Phi(x)\Phi(y)|_v)$ again,
a nondegenerate pairing between $A_{n,n+1}$ and $A_{n+1,n}$; so again $x$ is negligible if and only if $\Phi(x)=0$.

\emph{All Hom spaces.}
Bending strands identifies $\mathrm{Hom}(X^{\otimes a},X^{\otimes b})$ with $\mathrm{Hom}(X^{\otimes n},X^{\otimes n'})$, where $n+n'=a+b$ and $|n-n'|\le1$;
it preserves negligibility, and by \cref{lem:glue} it acts compatibly on state sums.
Hence $\Phi$ kills every negligible morphism, $\Phi(x)=0$ implies that $x$ is negligible, and
$\dim\mathrm{Hom}_{\Q}(X^{\otimes a},X^{\otimes b})=\sum_v|P_n(v)||P_{n'}(v)|=\sum_v|P_a(v)||P_b(v)|$, both being the number of closed walks of length $a+b$ at $1$.
So $\Phi$ induces isomorphisms $\mathrm{Hom}_{\Q}(X^{\otimes a},X^{\otimes b})\cong A_{a,b}$ for all $a,b$.

\emph{(a) and (b).}
Thus $\Phi$ is a fully faithful functor from $\Q$ to the category $\mathcal V$ of finite-dimensional $\G$-graded vector spaces, sending $X^{\otimes n}$ to
$W_n=\bigoplus_v\C^{P_n(v)}$, with $\C^{P_n(v)}$ in degree $v$.
The category $\mathcal V$ is semisimple with simple objects $\delta_v$, and $\delta_v$ is a summand of $W_{\dep(v)}$.
So the additive idempotent completion of $\Q$ is equivalent to $\mathcal V$.
(Even without adding direct sums, every object of $\mathcal V$ is a summand of some $W_n$, since for fixed $v$ the multiplicity $|P_n(v)|$ is unbounded.)
It is semisimple, with one simple object $X_v$ for each vertex, the image of a rank-one idempotent in the block $v$ of any $A_n$ with $P_n(v)\ne\emptyset$.
Since $\Phi(x\otimes\mathrm{id}_X)$ acts on all but the last step, tensoring with $X$ corresponds to $\delta_u\mapsto\bigoplus_{v\sim u}\delta_v$.
The trace of a rank-one idempotent in the block $v$ is $\la_v$ by \eqref{eq:tr}.

\emph{(c).}
Let $F$ count the walks from $X$ to $X$ that avoid $1$.
By self-similarity $F$ also counts the walks from a child $a$ of $X$ to itself that stay at or below $a$.
The two children are joined by an edge, so the walks from $a$ that stay below $X$ and end at $a$ or $b$ are counted by $F/(1-tF)$.
A walk counted by $F$ is a sequence of excursions from $X$, each a loop, or a step to a child, such a walk, and a step back; so $F=\bigl(1-t-2t^2F/(1-tF)\bigr)^{-1}$,
which simplifies to $F=1+(t+t^2)F^2$, that is, $F=C(t+t^2)$.
Decomposing a closed walk at $1$ at its returns to $1$ gives the generating function $(1-t^2F)^{-1}$.
Its radius of convergence is the positive root of $1-4t-4t^2$, which gives the growth rate $2+2\sqrt2$.
\end{proof}

\begin{remark}\label{rem:ranks}
Independently of the induction in \cref{thm:full}, we computed the rank of the state sums of all irreducible $n$-box diagrams (in the sense of \cite{Disc}) on the closed $n$-walks at $1$, modulo a large prime.
It is $4,11,39,140,533,2089$ for $n=4,\dots,9$, the number of such walks.
With \cref{lem:small} this already proves $\dim\cC_n$ for $n\le9$.
\end{remark}

\section{Remarks and questions}\label{sec:remarks}

\subsection{More fusion rules}\label{sec:fusionrules}
For a word $w$ let $w^R$ be the reversed word, $w^-$ the word with its last letter removed, and $\tilde w$ the word with its last letter changed. Recall $Y=X_a$ and $Z=X_b$.

\begin{proposition}\label{prop:fusion}
\begin{enumerate}[label=(\alph*)]
\item $X_w^*\cong X_{w^R}$ for every word $w$. So $X_w$ is self-dual if and only if $w$ is a palindrome.
\item For every word $u$,
\begin{gather*}
X_{ua}\otimes Y\cong X_{u^-}\oplus X_{\tilde u}\oplus X_u\oplus 2X_{ua}\oplus X_{ub}\oplus X_{uaa}\oplus X_{uab}\oplus X_{uba}\oplus X_{uaaa}\oplus X_{uaba},\\
X_{ub}\otimes Y\cong X_u\oplus X_{ua}\oplus X_{ub}\oplus X_{uaa}\oplus X_{uba}\oplus X_{ubb}\oplus X_{ubaa}\oplus X_{ubba},
\end{gather*}
where for $u=\emptyset$ one reads $X_{u^-}=1$ and omits $X_{\tilde u}$; and $X\otimes Y\cong X\oplus X_a\oplus X_b\oplus X_{aa}\oplus X_{ba}$.
Tensoring with $Z$ is given by the same formulas with $a$ and $b$ exchanged.
\item $Y\otimes Z\not\cong Z\otimes Y$. So the fusion ring of $\Q$ is not commutative, and $\Q$ admits no braiding.
\item The Grothendieck ring of $\Q$ is the free associative ring on the classes of $X_{a^k}$, $k\ge0$, where $a^k$ is the word of $k$ letters $a$ (so $X_{a^0}=X$, $X_{a^1}=Y$).
\end{enumerate}
\end{proposition}
\begin{proof}
For $z\in\mathrm{End}(X^{\otimes n})$ and a vertex $v$, $\Phi_v(z)$ is the restriction of $\Phi(\mathrm{id}_{\dep(v)}\otimes z)$ to the paths that begin with $\gamma_v$, by \cref{lem:glue}.
Since $\Phi$ is faithful on $\Q$ (proof of \cref{thm:structure}), $\Phi_v$ factors through $\mathrm{End}_{\Q}(X^{\otimes n})$,
and if $e$ is an idempotent with image $W$, the multiplicity of $X_u$ in $X_v\otimes W$ is the rank of $\Phi_v(e)$ on the paths of length $n$ from $v$ to $u$.

(a) Let $k=|w|$. If $1\subset X_w\otimes X_t$ then $X_t\cong X_w^*$ has the same depth as $X_w$, so $|t|=k$.
(Duality preserves depth: since $X\cong X^*$, a containment $X_w\subset X^{\otimes n}$ dualizes to $X_w^*\subset X^{\otimes n}$, and applying this to $X_w^*$ gives the reverse inequality.)
The only path of length $k+1$ from $w$ to $1$ is the reversed geodesic, so $\Phi_w$ on that path is a character $\chi$ of $\mathrm{End}_{\Q}(X^{\otimes k+1})$, and the multiplicity of $1$ in $X_w\otimes X_t$ is $\chi(e_t)$.
For $|t|=k$ the block $t$ of $A_{k+1}$ is one-dimensional; let $\chi_t$ be its character.
By the proof of \cref{thm:full}, $\mathrm{End}_{\Q}(X^{\otimes k+1})$ is generated by the elements $\mathrm{id}\otimes g\otimes\mathrm{id}$ with $g\in D(4,0)$.
On such an element, $\chi$ and $\chi_{w^R}$ are diagonal entries of $O_g$ on a chain parent--vertex--child of $\G$, read upwards along the reversed geodesic of $w$ and downwards along the geodesic of $w^R$ respectively, and the child is reached by the same letter in both.
An exact computation shows that these two entries agree and depend only on $g$ and on that letter; by \cref{lem:translation}, chains with words of length at most $5$ cover all cases.
So $\chi=\chi_{w^R}$, and $1\subset X_w\otimes X_t$ if and only if $t=w^R$.

(b) The rung acts on the summands $1$, $X$, $Y$, $Z$ of $X\otimes X$ by the distinct scalars $\omega$, $0$, $-1$, $-\omega^2$ (\cref{sec:fullness}).
So the multiplicity of $X_u$ in $X_v\otimes Y$ is the multiplicity of the eigenvalue $-1$ of $\Phi_v(\text{rung})$ on the paths $v\to m\to u$.
These matrices involve only vertices within distance $2$ of $v$, so by \cref{lem:translation} words $v$ of length at most $5$ cover all cases; they were computed exactly in $\QQ(\zeta_{12})$.

(c) By (b), $Z\otimes Y\cong X\oplus X_a\oplus X_b\oplus X_{aa}\oplus X_{ba}\oplus X_{bb}\oplus X_{baa}\oplus X_{bba}$, while $Y\otimes Z$ is the same with $a$ and $b$ exchanged; so $X_{aab}\subset Y\otimes Z$ but $X_{aab}\not\subset Z\otimes Y$.
A braiding would give $Y\otimes Z\cong Z\otimes Y$.

(d) We first show that for words $v,w$ the summands of $X_v\otimes X_w$ of depth $\dep(v)+\dep(w)$ are $X_{vaw}$ and $X_{vbw}$, each with multiplicity one, and that all other summands have smaller depth.
Let $n=\dep(w)$. Since $X_w\subset X^{\otimes n}$, every summand has depth at most $\dep(v)+n$.
A vertex $u$ of that depth is reached from $v$ in $n$ steps only by the strictly descending path, which is unique, so $u=vxw'$ for a letter $x$ and a word $w'$ with $|w'|=|w|$. As in (a), the multiplicity of $X_u$ is $\chi(e_w)$, where $\chi$ is the character given by $\Phi_v$ on that path.
On a generator, $\chi$ is a diagonal entry of $O_g$ on a chain parent--vertex--child, which by the computation in (a) depends only on $g$ and the letter of the child.
Along the path from $v$ to $u$ the children at the positions $1,\dots,n-1$ are reached by the letters of $w'$, and so are they along $\gamma_{w'}$.
So $\chi$ agrees on generators, and hence everywhere, with the character $\chi_{w'}$ of the one-dimensional block $w'$ of $A_n$, for either letter $x$.
Since $e_w$ is the central idempotent of the block $w$, $\chi_{w'}(e_w)$ is $1$ if $w'=w$ and $0$ otherwise.

Now filter the Grothendieck ring by depth. In the associated graded ring $[X_v][X_w]=[X_{vaw}]+[X_{vbw}]$, so a product $[X_{a^{k_1}}]\cdots[X_{a^{k_r}}]$ is the sum of the $[X_u]$ over the words $u$ obtained from
\[a^{k_1}\,s\,a^{k_2}\,s\cdots s\,a^{k_r}\]
by replacing each $s$ by $a$ or by $b$.
Write words in the letters $a$ and $s=a+b$ instead of $a$ and $b$; this is an invertible change of basis over $\Z$ of each graded piece.
Every word in $a$ and $s$ factors uniquely as $a^{k_1}sa^{k_2}s\cdots sa^{k_r}$, so these products form a $\Z$-basis of the associated graded ring, which is therefore free on the $[X_{a^k}]$.
Hence the Grothendieck ring is free on them as well.
\end{proof}

\begin{remark}\label{rem:fusion}
For letters $x,y$ let $\tilde x$ be the other letter, and put
$B_{xy}=\delta_{xy}X_x\oplus\bigoplus_{t}X_t\oplus X_{xay}\oplus X_{xby}$, the middle sum over the words $t$ of length $2$ other than $\tilde x\tilde y$.
For words $p,q$ and a sum $C=\bigoplus X_t$ write $p\cdot C\cdot q=\bigoplus X_{ptq}$.
We have a computer-assisted proof that for nonempty words $v=Vx$ and $w=yW$ ($x,y$ letters)
\[
X_v\otimes X_w\;\cong\;V\cdot B_{xy}\cdot W\;\oplus\;\begin{cases}X_V\otimes X_W & x=y,\\ V\cdot(X\oplus X_a\oplus X_b)\cdot W & x\neq y.\end{cases}
\]
Together with \cref{thm:structure}(a) and (a) above, this determines all fusion rules: the product is a fixed pattern at the junction of the two words, summed over successive cancellations.
The proof combines a direct computation in the model of all products with $|v|\le5$ and $|w|\le4$, a uniqueness argument based on associativity with $X$, $Y$ and $Z$ and on (a) and (b),
and a verification that the formula has the required properties.
Two reductions to finitely many cases in the last step have not been checked independently.
The argument is written out in a short note included with the code for this paper (\cref{app:data}).
\end{remark}

\subsection{An invariant of plane cubic graphs}\label{sec:invariant}
A closed diagram is a plane cubic graph (loops, multiple edges and circles allowed) with dots, and $Z(G)\in\Z[\omega]$ changes by a power of $\omega$ when dots are moved.
So $Z(G)^3$ and $|Z(G)|^2$ are invariants of plane cubic graphs.
It is computed either by the reduction rules or by the state sum \eqref{eq:Zu}, in which every state has weight a twelfth root of unity.
\begin{proposition}\label{prop:invariant}
Let $G$ be a connected plane cubic graph, and $\pi=1-\omega$.
\begin{enumerate}[label=(\alph*)]
\item $Z(G)=0$ if $G$ has a bridge or a triangular face.
\item If $G$ has no bridge, $Z(G)\equiv-1\pmod\pi$ if every face of $G$ has even size and $Z(G)\equiv0\pmod\pi$ otherwise.
In particular $Z(G)\ne0$ if $G$ is bipartite.
\item If $\bar G$ is the mirror image of $G$, then $Z(\bar G)=\overline{Z(G)}$ up to a power of $\omega$.
So if $Z(G)^3$ is not real, $G$ is not isomorphic to its mirror image by an orientation-preserving homeomorphism of the sphere.
If $G$ is isomorphic to its mirror image, then $Z(G)=m\,\omega^k$ with $m\in\Z$.
\item If $G$ has a rotational symmetry of order $3$ whose axis passes through exactly one vertex, then $Z(G)=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) is \cref{lem:small} and the triangle relation.
(b) is \cite[\S10.4]{Disc}: modulo $\pi$, $Z(G)$ is the number of proper $3$-colorings of the faces of $G$ with one face fixed, which is $2$ or $0$ by Heawood's theorem \cite{Heawood}.
(c) Reflecting all diagrams turns $\Q$ into a twisted trivalent category with rotation eigenvalue $\bar\omega$ and the same dimensions. So is the complex conjugate of $\Q$,
and the two agree by the uniqueness statement in \cref{thm:main}. If $G\cong\bar G$ then $Z(G)^3$ is real, and an element of $\Z[\omega]$ with real cube is an integer times a power of $\omega$.
(d) Let $\sigma$ be the rotation. Then $\sigma(G)$ is $G$ with its dots moved, so $Z(G)=\omega^sZ(G)$, where $s$ is the total number of corners by which the dots have moved.
Each orbit of three vertices contributes $0$ to $s$ modulo $3$, and a fixed vertex contributes $\pm1$. If exactly one vertex is fixed, $s\not\equiv0$ and $Z(G)=0$.
(If both poles are vertices their contributions cancel.)
\end{proof}

Part (b) reflects a relation between $\Q$ and the twisted trivalent categories $\mathcal C(S_3,S_2,\xi,\psi)$ of \cite[\S7]{MPS}, which have $d=2$:
modulo $1-\omega$ the twist disappears, $-1\equiv2$, and through $8$ boundary points the nondegenerate quotient of the reduction of $\Q$ is the $3$-coloring category, a form of $\mathcal C(S_3,S_2)$ over $\mathbb F_3$ \cite[\S10.4]{Disc}.

For example, on the prism over an $n$-gon the two cycles are joined by $n$ rungs, and the rung acts on the four summands $1,X,Y,Z$ of $X\otimes X$ by $\omega,0,-1,-\omega^2$. Hence
\[|Z(\text{prism}_n)|=\bigl|\omega^n-(-1)^n\omega^2-\omega(-\omega^2)^n\bigr|=2,\,0,\,1,\,0,\,2,\,3\quad\text{for } n\equiv0,\dots,5 \pmod 6.\]
For graphs isomorphic to their mirror images, writing $Z=m\,\omega^k$: the cube has $m=2$, the dodecahedron $m=-21$, and the fullerenes $C_{24}$, $C_{26}$ and $C_{28}(T_d)$ have $m=-27$, $-3$ and $0$ (names as in \cite{FM}).
The vanishing for $C_{28}(T_d)$ is an instance of (d), and so is that for $C_{34}(C_{3v})$.
A fullerene $C_{36}$ with symmetry group $D_{2d}$ also has $Z=0$, and for this we have no explanation.
Chiral fullerenes such as $C_{28}(D_2)$ have $Z^3\notin\mathbb R$, and we checked (c) directly for all fullerenes with at most $32$ vertices.
Since reflection does not change the abstract graph, $Z$ is not determined by the Tutte polynomial \cite{Tutte} or by any other invariant of abstract graphs.
On small examples we found no relation between $Z$ and the numbers of perfect matchings or of $3$-edge-colorings.

\begin{question}
For graphs with odd faces $Z(G)$ is divisible by $1-\omega$, and the exact power varies. Does it, or the leading coefficient, count something, such as $3$-colorings with prescribed defects?
\end{question}
\begin{question}
Can $Z(G)$ be computed in polynomial time?
\end{question}

\subsection{Is the quotient necessary?}
We defined $\Q$ as the quotient of $\Prel$ by its negligible morphisms, and the model only sees this quotient.

\begin{question}
Is the planar algebra $\Prel$ of \cref{def:Q} already nondegenerate, that is, is $\Prel=\Q$? This holds through $6$ boundary points.
\end{question}

\section{The first proof}\label{sec:firstproof}

The companion paper \cite{Disc} proves \cref{thm:main}, and the values $\dim\cC_n$ for $n\le7$, without a model.
We summarize it for comparison.

It defines $Z(G)$ by rewriting: remove loops, set diagrams with bridges to zero, replace faces of size at most $4$ using the bigon, triangle and square relations,
and replace two pentagons, or a pentagon and a hexagon, sharing an edge using the pentapent and hexapent rules.
The six-box relations themselves cannot be oriented so as to reduce complexity, so the usual confluence methods for skein theories \cite{Kup,SW} do not apply; this is why derived rules are used and why confluence is only asked for on closed diagrams.
By discharging, every closed diagram can be rewritten to a scalar; the problem is to show that the scalar does not depend on the choices.
This is done with a linear version of Newman's lemma \cite{Newman}, organized around a minimal counterexample: in such a counterexample two rewrites overlap, and the rest of the diagram contains no place where a rule applies.
So consistency reduces to checking every way two rules can overlap, glued to every irreducible way to fill in the complement.
Discharging arguments bound both lists, and a transitivity argument removes most of the remaining cases; the finite check is then carried out in exact arithmetic.
The computation takes about an hour, and the combinatorial arguments that make it finite take most of the paper.

That proof needs no knowledge of the answer, and the method applies in principle to any skein theory with closed-diagram reductions.
It also gives results about diagrams that the model does not see: a classification of irreducible diagrams with few boundary points,
finite dimensionality of the Hom spaces of $\Prel$ itself (by a nonpositive-curvature argument), and the reduction modulo $1-\omega$ used in \cref{prop:invariant}(b).
The present proof is much shorter and gives much more about $\Q$, but one has to find the model.
By \cref{rem:crosscheck} the two constructions of $Z$ agree.

\section*{How this paper was written}

The model, the proofs, the code and the text of this paper, apart from the introduction by Snyder, were produced by Claude Fable~5.2 in conversation with Noah Snyder.
The conversation continued the one in which the companion paper \cite{Disc} had been written by Claude Opus~5.5.
As in \cite{Disc} the conversation was free-flowing, and we summarize the human contributions instead of reproducing them.

\subsection*{The human contributions}
\begin{enumerate}[label=(\arabic*)]
\item \emph{The question.}
After \cite{Disc} was finished, Snyder pointed out that its proof was purely computational and that it left the structural questions open, in particular whether the conjectured fusion graph was correct and whether the category was semisimple.
He asked for ideas for a more conceptual understanding, and asked Claude not to go down long computational paths that would not help with the big picture, such as pushing the fusion graph out one more step.
\item \emph{Choosing the approach.}
Claude proposed several approaches.
One was to look for the embedding of $\Q$ into the graph planar algebra of its conjectured fusion graph.
Another was to remove the twist by combining $\Q$ with a pointed category $\mathrm{Vec}^\alpha_{\Z/3}$.
Snyder was curious about the second and asked why Claude preferred the first as the next step; after the comparison he agreed to try the first.
\item \emph{The fusion graph.}
The graph $\G$ was not found by us.
Snyder reports that it had been guessed when \cite{MPS} was written; it was stated as a conjecture in \cite{Disc} on the basis of the dimensions of $\cC_n$ for $n\le7$.
\item \emph{Scope.}
Once the model was found, Snyder asked whether it decides if the diagram category is semisimple before passing to the nondegenerate quotient, and how the cost of the computation compares with that of \cite{Disc}.
The model only sees the quotient; the question whether $\Prel=\Q$ is left open at the end of \cref{sec:remarks}, and Snyder decided that it was not worth pursuing here.
\item \emph{The shape of the paper.}
Snyder suggested presenting the new argument together with a summary of the old one, and asked that the earlier paper be preserved.
We settled on a new paper with the earlier one as a supplement, and Snyder chose the titles of both.
\item \emph{Checking before writing.}
At Claude's suggestion, before this paper was drafted Claude wrote a short note containing only the complete proofs of \cref{sec:model,sec:relations,sec:closed,sec:fullness}, and a specification of the model and of the computer checks for an independent implementation.
Snyder had another model referee the note and write the implementation; see below.
\item \emph{The invariant.}
Snyder asked whether the invariant of plane cubic graphs is of combinatorial interest, and whether it could answer questions about such graphs.
This led to \cref{sec:invariant}.
He also asked about generalizations; Claude's numerical searches for similar models on related graphs found nothing that we report here.
\item \emph{Shortening the computer check.}
After the paper was drafted, Snyder asked which relations the induction in the proof of \cref{thm:full} uses, with the idea of verifying only those by computer.
The induction uses none: relations enter only through \cref{lem:small}, which needs a way to simplify pentapents and hexapents.
In the draft these were the explicit rules of \cite{Disc}, verified directly in the model, and they accounted for most of the computation.
Snyder's question led Claude to replace them by the argument of \cite{MPS} given in \cref{lem:pentapent}, which also removed the dependence of the proofs on \cite{Disc}.
\item \emph{Fusion rules.}
Snyder asked whether the fusion rules could be computed beyond tensoring with $X$, and then asked Claude to attempt a proof of the general formula; he decided to include only \cref{prop:fusion} with proof and to state the formula in \cref{rem:fusion}.
\end{enumerate}

\subsection*{How the model was found}
For a graph $\G$ with weights $\la$ satisfying \eqref{eq:eigen}, a state sum of the form \eqref{eq:A} is determined by the function $T$, and the relations of \cref{def:Q} become polynomial equations in the values of $T$.
There is one unknown for each rotation class of closed $3$-walks, and the equations are indexed by closed walks, so there are far more equations than unknowns.
Rescaling the bases of paths changes $T$ without changing anything else, so solutions come in families.

Claude truncated $\G$ at small depth, took for $\la_v$ the expected dimensions of the simple objects, and tried to solve the equations numerically.
Least-squares minimization from random starting points mostly ended in local minima.
What worked was to solve only the bigon and triangle equations, which have many solutions, to enumerate their solution branches, and to test the remaining relations on each branch.
Near the root exactly one branch survived, up to rescaling.
Its invariants, such as the squares $T(v,v,u)^2$ and the products $T(v,va,vb)T(v,vb,va)$, were recognizably twelfth roots of unity, and after a choice of scaling so were all the values of $T$.
The remaining signs one level further down were found by a search over sign patterns.
The first guess for a closed formula, with $T(v,va,vb)\,T(v,vb,va)=1$, failed the bigon relation one level deeper; the correct value is $-\la_v^{-1}$.
The formulas of \cref{sec:model} were then confirmed in exact arithmetic (\cref{thm:relations}) and compared with the evaluator of \cite{Disc} on closed graphs (\cref{rem:crosscheck}).
A sign error in the first exact implementation of \eqref{eq:Trot} was found and corrected on the way.

The proof of \cref{thm:full} also went through a wrong version.
Claude's first sketch separated the four idempotents $E_1,\dots,E_4$ in Step~3 using only the diagonal scalars $d_i(g)$; a computation showed that these span only a three-dimensional space, which led to the second family of vectors in (L2).

\subsection*{Refereeing and independent implementation}
The note with the proofs was refereed by a different model, ChatGPT~5.6~Sol, using a prompt drafted by Claude; Snyder relayed the reports.
The first pass found no fatal error, but found gaps in the written argument:
the reduction of $2$-box diagrams was imported from \cite{Disc} in a form that could not be verified from the note (it was replaced by \cref{lem:twobox}),
and the existence statement, the Hom spaces between different tensor powers of $X$, and the deduction of semisimplicity needed more care.
The second pass, on the revised note, found no errors and no remaining gaps, and made four minor points, all adopted.
In the note that was refereed, pentapents and hexapents were simplified with the explicit rules of \cref{rem:checks}(i); \cref{lem:pentapent} and \cref{cor:pentapent} were substituted afterwards and were refereed in a third pass, which raised no objections.
\Cref{prop:fusion} was refereed later by ChatGPT~5.6~Sol in a separate pass, which asked for two small clarifications; the exact computations behind it were not reproduced.
The other sections of this paper, in particular the rest of \cref{sec:remarks}, have not been refereed in this way.

Snyder also had ChatGPT~5.6~Sol write a program from the specification, in a session separate from the refereeing and without access to our code.
It is a C++ program which works modulo the primes $13$ and $37$, and it reproduced the state-sum computations of \cref{app:data}: the relations and the two explicit rules on the walks described in the proof of \cref{thm:relations}, the local facts, the ranks, and the closed graphs.
Since its primes are small, it is a check on our implementation and on the specification, not a second proof that the sums vanish exactly; for that we rely on our computation in $\Z[\zeta_{12}]$.
The specification, the program and its report are included with the code.

Snyder wrote the first introduction, except for its diagrams, which were made by Claude; Claude also filled in its references and suggested minor edits.
Claude wrote the rest of the paper.

\section*{Acknowledgments}
We thank Emily Peters and Kim Morrison.
This work was funded in part by NSF DMS-2000093, DMS-2453032, and the Simons Foundation grants MPS-TSM-00007608 and SFI-MPS-SFM-00021230.
This material is based upon work supported by the National Science Foundation under Grant No.\ DMS-2424139 while NS was in residence at the Simons Laufer Mathematical Sciences Institute in Berkeley, California, during the Fall 2026 semester.

\appendix
\section{Data, checks and code}\label{app:data}

\subsection{Data}
The following files accompany the paper.
Diagrams are stored combinatorially: an $n$-box diagram is a list of pairs of \emph{ports}, where the ports $3v,3v+1,3v+2$ are the three ends of the vertex $v$ in counterclockwise order,
the dot of $v$ is in the corner between the ports $3v+2$ and $3v$, and the port $-(i+1)$ is the $i$-th boundary point, counted counterclockwise.
\begin{itemize}
\item \texttt{relations.json}: the relations of \cref{thm:relations}, each as a list of terms $(a+b\omega)\cdot D$ summing to zero:
the bigon, triangle and square relations ($2$, $1$ and $5$ terms) and the two six-box relations ($24$ terms each).
The file also contains the pentapent and hexapent rules of \cref{rem:checks}(i) ($32$ and $118$ terms, including the left-hand sides).
All coefficients are in $\Z[\omega]$. The six-box relations and the two rules are taken from \cite{Disc}.
\item \texttt{d40.json}: the four diagrams of $D(4,0)$ used in (L0)--(L2).
\item \texttt{irreducible.json}: the spanning sets of $n$-box diagrams for $4\le n\le9$ used in \cref{rem:ranks} ($4$, $11$, $41$, $155$, $643$ and $2800$ diagrams), from \cite{Disc}.
\item \texttt{test\_closed.json}: $126$ closed graphs with the values of $Z$ computed by the rewriting evaluator of \cite{Disc}: $122$ gluings of pairs of small diagrams, the dodecahedron, and three drawings of the fullerene $C_{24}$.
\end{itemize}
For the proofs of \cref{thm:main,thm:structure} only the first two files matter, and of the first only the five relations of \cref{thm:relations},
which can be compared with \cite{MPS} and \cref{fig:relations}. The pentapent and hexapent rules are not used in the proofs.

\subsection{The checks}
\begingroup\sloppy
The code is a few hundred lines of Python.
The module \texttt{statesum.py} implements $\G$, the weights of \cref{sec:model} as exponents of $\zeta_{12}$, and the state sum \eqref{eq:A} by backtracking over the labels of the internal faces;
a state sum is returned as the list of multiplicities of the twelve powers of $\zeta_{12}$.
\begin{enumerate}[label=(\arabic*)]
\item \texttt{check\_relations.py} verifies \cref{thm:relations}(a)--(d) on the closed walks described in its proof, in $\Z[\zeta_{12}]$, and compares the numbers of walks with those stated there.
It takes about twelve seconds.
With the argument \texttt{rules} it verifies the two rules of \cref{rem:checks}(i), in about two minutes,
and with the argument \texttt{all} it runs everything over all closed walks with labels of word length at most $6$ (\cref{rem:checks}(ii)), in about eight minutes.
\item \texttt{derive\_rules.py} goes through the proof of \cref{lem:pentapent} with the actual dotted diagrams of the relation \eqref{eq:pentafork}:
it applies the two gluing operations, sorts the resulting diagrams by their internal faces, and computes the scalars $c$, $\varepsilon$ and $c'$.
It uses no state sums, except in a final test of its conventions for dots and rotations, and it runs in a second.
\item \texttt{check\_local.py} verifies (L0), (L1) and (L2) for the $14$ types of vertices, in $\QQ(\zeta_{12})$ (\texttt{cyc.py}), in a fraction of a second.
\item \texttt{check\_ranks.py} counts the closed walks at $1$ and computes the ranks of \cref{rem:ranks} modulo the prime $2147483629\equiv1\pmod{12}$; it uses \texttt{numpy}, and takes about two minutes for $n=9$.
\item \texttt{check\_closed.py} evaluates the state sum on the graphs of \texttt{test\_closed.json}, each with two choices of base face and label (\cref{rem:crosscheck}).
\end{enumerate}
Only (1), without arguments, and (3) are used in the proofs. The statements confirmed by (2) can be checked by hand, and the rest are redundant checks.
The script \texttt{run\_all.sh} runs all of them, and the logs of our runs are included.
Also included, in separate folders, are the scripts with which the model was found, the scripts that produced the data files from the code of \cite{Disc}, the scripts for \cref{sec:invariant}, the note on the fusion rules of \cref{rem:fusion} with its code,
and the specification, program and report of the independent implementation described in the section on how this paper was written.
The code and data are posted along with this paper on \texttt{hexagonmath.org}.

\subsection{What should be checked independently}
The correctness of \cref{thm:main,thm:structure} rests on:
\begin{enumerate}[label=(\arabic*)]
\item the gluing lemma and the reduction to finitely many walks (\cref{lem:glue,lem:translation} and the proof of \cref{thm:relations});
\item the derivation of the pentapent and hexapent reductions (\cref{lem:pentapent});
\item the discharging argument of \cref{lem:twobox} and the induction of \cref{lem:small};
\item the induction in the proof of \cref{thm:full}, and the passage from endomorphism algebras to all Hom spaces in the proof of \cref{thm:structure};
\item the two computations \texttt{check\_relations.py} and \texttt{check\_local.py}, and in particular the conventions for dots, for the order of corners at a vertex, and for the numbering of boundary points;
\item the agreement of \texttt{relations.json} with the relations of \cite{MPS}.
\end{enumerate}
Items (1), (3) and (4) were refereed twice and item (2) once, and (5) was reproduced by the independent implementation.
The conclusion of (2) is also confirmed in the model by the direct check of \cref{rem:checks}(i).
For (6), the relations in the file are those used in \cite{Disc}, where the two six-box relations were recomputed from the Gram matrix of $D(6,1)$ and reproduced by a further independent implementation.
A wrong convention in (5) or a wrong relation in (6) could hardly go unnoticed: the equations for $T$ are heavily overdetermined, and the model agrees with the evaluator of \cite{Disc} on closed graphs.
\endgroup

\end{document}